\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1in,vmargin=0.91in,headheight=15pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,tabularx,etoolbox,needspace,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{15344A}
\definecolor{source}{HTML}{1D4F73}
\definecolor{citation}{HTML}{086657}
\definecolor{crossref}{HTML}{803D2E}
\colorlet{DarkBlue}{source}
\colorlet{DarkRed}{crossref}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,bookmarksdepth=2,
 colorlinks,linkcolor=crossref,citecolor=citation,urlcolor=source,linktoc=all,
 pdftitle={Effective Lang Exceptional Loci in Projective Families and Applications to Hyperbolicity},
 pdfauthor={Kun He and Wenjie Jian},pdfdisplaydoctitle,pdflang=en-US,
 pdfsubject={Arithmetic geometry, birational geometry and complex hyperbolicity},
 pdfkeywords={Lang exceptional locus, log general type, specialization, hyperbolicity, projective families}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\setlist{leftmargin=2em,topsep=4pt,itemsep=2pt,parsep=0pt}
\setlist[enumerate]{label=\textup{(\roman*)}}
\AtBeginEnvironment{thebibliography}{\small\raggedright}
\apptocmd{\thebibliography}{\setlength{\itemsep}{4pt plus 1pt}}{}{}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\JJ}{\mathcal J}
\newcommand{\Expectation}{\mathbb E}
\newcommand{\EE}{\mathcal E}
\newcommand{\XX}{\mathcal X}
\newcommand{\gt}{\mathrm{gt}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\GM}{\textup{(GM)}}
\newcommand{\GLang}{\textup{(L)}}
\newcommand{\Alg}{\textup{(A)}}
\newcommand{\Num}{\textup{(N)}}
\newcommand{\Surf}{\textup{(S)}}
\newcommand{\Cut}{\textup{(D)}}
\newcommand{\snc}{\textup{snc}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\cBB}{\mathcal B}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\stacks}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{#1}}}
\newcommand{\applink}[1]{\hyperref[#1]{Appendix~\ref*{#1}}}

\renewcommand{\subsectionmark}[1]{}
\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{0em}{2.35em}{#1}{#2}}
\makeatother
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
   {-2.9ex \@plus -.6ex \@minus -.3ex}%
   {1.65ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\makeatother
\title{\vspace*{-2.1em}\color{ink}\bfseries\LARGE
Effective Lang Exceptional Loci in Projective Families\\[2pt]
and Applications to Hyperbolicity}
\author{Kun He\thanks{Renmin University of China.
 \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}.}
 \and Wenjie Jian\thanks{Beijing Institute of Technology.
 \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}.}}
\date{\vspace{-0.4em}\small December 26, 2026\vspace{-0.7em}}
\begin{document}
\pdfbookmark[1]{Abstract and contents}{front}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Given a projective family in characteristic zero, which points lie on a positive-dimensional subvariety of their fiber that fails to be of general type?
We prove that a single closed subset of the total space records exactly these points in every family if and only if the corresponding union is nondense on each smooth complex projective variety of general type.
We follow a prescribed point through degeneration and use a double cover to reduce the relative problem to absolute nondensity.
For geometrically integral projective varieties with a proper closed boundary we compute the log Kodaira dimension and the reduced ideal of the exceptional locus over explicitly presented finitely generated fields, using the good log minimal model theorem in the adjoint test.
A computable bound for hypersurface sections gives a finite recursion and a uniform genus--degree inequality.
With varying boundary we obtain equations on finitely many strata.
With empty boundary we compute one closed locus, including over singular and reducible fibers.
For each degree at least five we compute the full open set of smooth surfaces in projective three-space containing no rational or elliptic curve.
Under the exclusion of Zariski dense entire curves on smooth surfaces of general type, this is precisely the Kobayashi hyperbolic locus.
\end{abstract}

\begingroup
\small
\hypersetup{linkcolor=source}\fontsize{10}{13.2}\selectfont
\renewcommand{\contentsname}{\large\color{ink}Contents}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

Let $X$ be a smooth quintic surface in $\PP^3$ and let $x$ be a point of $X$.
Whether a line on $X$ passes through $x$ is a question of elimination on the Grassmannian.
How can we test whether \emph{any} integral curve of geometric genus zero or one passes through $x$?
A search in increasing degree has no evident stopping rule. If we vary the equation of $X$, a second difficulty arises. A curve can split in a special fiber, and we have to follow the component through the specified point.

In this paper we compute the incidence of such pairs $(X,x)$ and its projection to the space of equations. The method applies in arbitrary dimension to the union of all positive-dimensional subvarieties that fail to be of general type. We first allow a boundary and compute the union on finitely many strata of the parameter space. We then show why the answers fit together into a closed set on the total space when the boundary is empty. In the surface case the geometric computation also gives a test for hyperbolicity with a separate analytic input.

The geometric Lang conjecture in the formulation of Abramovich and Voloch~\cite[Conjecture~1.1(3)]{AV} predicts a proper closed exceptional locus on a projective variety of general type.
OpenAI's geometric theorem~\cite[Theorem~14.1]{V} treats pairs and gives a uniform lower bound for log canonical classes off that locus.
The discussion following Theorem~C in~\cite[\S1.3]{V} distinguishes finding equations for the intrinsic locus from producing an exceptional set for a height inequality.
The position of \emph{every} exceptional subvariety matters for the incidence problem.

\subsection{The exceptional locus of a pair}

All schemes are of finite type over a field of characteristic zero unless a base change is specified.
Computations use exact equations.
Let $K$ be a finite extension of $\Q(t_1,\ldots,t_r)$, given by a transcendence basis and an irreducible polynomial for a primitive element.
We allow $r=0$.
Let $X\subseteq\PP^N_K$ be geometrically integral and projective, and let $D\subsetneq X$ be a closed subset.
Homogeneous equations specify $X$ as a scheme and $D$ as a set.
We allow singularities, the empty boundary, and boundary components of different codimensions.
For a single pair specified set-theoretically one may first take the radical ideal of $X$.

For an algebraically closed extension $k$ of $K$ and an integral closed subvariety $Y\subseteq X_k$ with $Y\nsubseteq D_k$, take a projective resolution
$i:T\to Y\hookrightarrow X_k$ on which $\Delta=(i^{-1}D_k)_{\red}$ is a simple normal crossings (\snc) divisor.
Write
\[
 J(T,\Delta)=K_T+\Delta,\qquad
 \kappa_D(Y)=\kappa(T,J(T,\Delta)).
\]
Here $\kappa$ denotes Iitaka dimension, with value $-\infty$ if all positive multiples have no nonzero section.
These definitions are independent of the chosen resolution (\Cref{lem:lift}).
We say $Y$ is \emph{of log general type relative to $D$} if $\kappa_D(Y)=\dim Y$, equivalently if $J(T,\Delta)$ is big.
We apply the same terminology to the pair when $Y=X_k$.
The intrinsic set to be computed is
\begin{equation}\label{eq:union}
 E_k(X,D)=D_k\ \cup
 \bigcup_{\substack{Y\subseteq X_k\ \mathrm{integral,\ closed},\ Y\nsubseteq D_k\\
                  \dim Y>0,\ \kappa_D(Y)<\dim Y}}Y .
\end{equation}
We take the union itself, without a closure operation, and write $E(X,D)$ when the geometric field is understood.
The definition is specific to log general type.
For example, when $D$ is empty we do not assume an identification with the exceptional set defined using rational images of abelian varieties \cite[Remark~4.3 and \S12.1]{Jav}.

A \emph{marked map} $f:(V,S)\to(X_k,D_k)$ is a morphism from a smooth integral projective variety with a reduced \snc\ divisor $S$ containing $\Supp f^{-1}D_k$.
We consider maps generically finite onto positive-dimensional images.
We use additive notation for line bundles.
A rational divisor class is \emph{pseudoeffective} if it is in the closure of the cone generated by effective divisors modulo numerical equivalence.

\paragraph{The good model input \GM.}
For a smooth complex projective variety with reduced \snc\ boundary and pseudoeffective log canonical class, we use the good log minimal model and effective exceptional comparison of~\cite[Theorem~11.1 and Lemma~2.2]{G}.
We denote the precise consequence \eqref{eq:comparison} by \GM.
The existence assertion guarantees termination of the adjoint test in \Cref{sec:adjoint}.

\begin{theorem}[Exact computation]\label{thm:main}
Assume \GM. One algorithm in all dimensions halts and computes $\kappa_D(X_{\overline K})$ and the saturated radical homogeneous ideal over $K$ of a closed subset $E\subseteq X$ such that
\[
                  E\times_K k=E_k(X,D)
\]
with reduced structures for every algebraically closed extension $k/K$.
If the pair is of log general type, $E$ is proper.
In that case, given an ample line bundle $H$ on $X$, the algorithm also computes $b\in\Q_{>0}$ such that over every such $k$, every marked map generically finite onto a positive-dimensional image meeting $X_k\setminus E_k(X,D)$ satisfies
\begin{equation}\label{eq:positive}
             K_V+S-bf^*H_k\quad\text{is pseudoeffective}.
\end{equation}
\end{theorem}

For a nonconstant morphism from a smooth integral projective curve $C$ meeting the same open in its image, the smallest marking gives
\begin{equation}\label{eq:curve}
 b\deg_C f^*H_k\ \le\ 2g(C)-2+\# f^{-1}(D_k).
\end{equation}
The count is on $C$, with no multiplicities.
For a normalization and divisorial boundary this is the count in Chen's formulation of logarithmic algebraic hyperbolicity \cite[Definitions~1.3 and~1.5]{Chen}.
The coefficient need not be optimal.
A positive-dimensional pair failing the log general type test has $E=X$ by definition.
For a point, $D=E=\varnothing$ and the inequality is vacuous.

\subsection{What can be computed on a family?}

To compute the exceptional locus in a family, one must account for subvarieties that occur only at special parameters. We first let the boundary vary and seek equations on each stratum.

\begin{restatable}[Families]{theorem}{familytheorem}\label{thm:family}
Assume \GM. Let $B$ be of finite type over $K$, let $\mathcal X\subseteq\PP^N_B$ be a closed subscheme, and let $\mathcal D\subseteq\mathcal X$ be closed, all given by finite presentations.
On the locus of geometrically integral fibers with proper boundary the algorithm computes a finite partition into locally closed reduced strata $B_i$. On each stratum it gives
\begin{enumerate}[label=\textup{(\roman*)}]
\item the common dimension and relative log Kodaira dimension of the geometric fibers,
\item equations of a relatively closed subset $\mathcal E_i\subseteq\mathcal X_{B_i}$ whose fiber over \emph{every} geometric point $u$ of $B_i$ has reduced support $E(\mathcal X_u,\mathcal D_u)$,
\item on strata of log general type, one rational $b_i>0$ for \eqref{eq:positive} for all geometric fibers and maps, with the specified relative very ample polarization.
\end{enumerate}
\end{restatable}

The polarization may be given by a second relative embedding.
Equations over a stratum are given on finite affine charts.
Taking the reduction after specialization in (ii) avoids imposing a scheme structure on how two exceptional components collide.

\begin{corollary}[Bounded presentations]\label{cor:uniform}
Assume \GM. From the ambient dimension and bounds on the numbers and degrees of the equations of $X$ and $D$, one can compute an upper bound on the sum of the degrees of the irreducible components of $E_{\overline K}(X,D)$.
Here even equations specifying $X$ only on supports are allowed, provided its geometric reduction is integral.
For $H=\OO_X(1)$ one can also compute one positive rational coefficient valid for all the pairs of log general type in this format.
\end{corollary}

\paragraph{Why the boundary matters.}
In $\PP^1\times\mathbb A^1$ take as boundary the three points $0,1,\infty$ in the fiber over zero and no other points. Every nonzero fiber is entirely exceptional. At zero the log canonical degree is one, so the exceptional set consists of just the three points. No closed set on the total space has these fibers. Even when the markings move in sections, collisions can change the answer, as in \Cref{ex:collision}.

\subsection{One closed set when the boundary is empty}

For a projective scheme $T$ over an algebraically closed field let
\begin{equation}\label{eq:E}
 E(T)=\bigcup_{\substack{Y\subseteq T_{\red}\ \mathrm{integral,\ closed}\\
                   \dim Y>0,\ \kappa(Y)<\dim Y}}Y .
\end{equation}
On an integral variety this is \eqref{eq:union} with $D=\varnothing$.
On an arbitrary scheme take the union over its reduced irreducible components. Indeed every integral subvariety is contained in a component, and its Kodaira dimension is intrinsic. A component itself is allowed as a witness. The empty scheme and zero-dimensional schemes have empty locus.

Let $\pi\colon\XX\to B$ be projective. We impose no flatness, smoothness or equidimensionality on $\pi$. For the qualitative question, consider the following assertion.
\begin{quote}
\textbf{\GLang.} On every smooth integral complex projective variety $M$ of general type, $E(M)$ is Zariski nondense in $M$.
\end{quote}
The implication from \GLang\ uses no general-type algorithm.

\begin{restatable}[Relative closedness]{theorem}{relativeclosed}\label{thm:closed}
Assertion \GLang\ is equivalent to the following statement. For every projective morphism $\pi\colon\XX\to B$ as above there exists a unique reduced closed subscheme $\EE\subseteq\XX$ such that for every algebraically closed field $\Omega$ and every $\bar b\colon\Spec\Omega\to B$,
\begin{equation}\label{eq:relative}
   \EE_{\bar b}(\Omega)=E(\XX_{\bar b})(\Omega).
\end{equation}
The locus after arbitrary base change $B'\to B$ is $(\EE\times_B B')_{\red}$.
In particular
\[
   B^{\gt}=B\setminus\pi(\EE)
\]
is Zariski open and consists exactly of the parameters for which every positive-dimensional integral subvariety of the geometric fiber is of general type.
\end{restatable}

The equality in \eqref{eq:relative} concerns the reduced support of the fiber. Even a reduced total space may have nonreduced fibers.
Allowing transcendental extensions of residue fields is essential in the reverse implication.

For effectivity it suffices to have the following algorithm, denoted by \Alg. Given a single smooth geometrically integral projective variety, decide general type and, in the positive-dimensional affirmative case, compute a proper closed set containing the exceptions and a positive coefficient as in \eqref{eq:num} off that set.
The full specifications are in \Cref{sec:effective}.
Taking $D=\varnothing$ in \Cref{thm:main} supplies \Alg\ under \GM. There is also a direct route from \Cref{thm:family} to the next result.
\begin{theorem}[Effective relative locus, assuming \Alg]\label{thm:algorithm}
Given projective equations over an explicitly presented finitely generated field of characteristic zero and a fixed relative very ample polarization $H$, one can compute equations for $\EE$, for $B\setminus B^{\gt}$ and, given a section $\sigma$, for $\sigma^{-1}\EE$, all with reduced structures. One can also compute a rational $b_0>0$ such that for every geometric fiber $T$ and every nonconstant morphism $u\colon C\to T$ from a smooth projective integral curve with $u(C)\not\subset E(T)$,
\begin{equation}\label{eq:relativecurve}
      b_0\deg_C u^*H\ \le\ 2g(C)-2 .
\end{equation}
The algorithm terminates in arbitrary dimension.
\end{theorem}

The coefficient is common to all the indicated maps. Replacing $H$ by $H^{\otimes m}$ divides a valid coefficient by $m$. We also obtain a divisor inequality for higher-dimensional sources in \Cref{prop:uniform}. We make no assertion about running time.

\subsection{Entire curves and the surface case}

For a complex projective scheme $T$ let $\operatorname{Ent}(T)$ be the union of the images of nonconstant holomorphic maps $\C\to T_{\red}^{\mathrm{an}}$.
We isolate the following analytic assertion.
\begin{quote}
\textbf{\Surf.} No smooth connected complex projective surface of general type admits a Zariski dense entire curve.
\end{quote}
This is the part of Guo, Hou and Xie~\cite[v3, Theorem~1.1]{GHX} needed for the analytic conclusions. We keep this input explicit so that the algebraic tests can be read independently. The numerical input \Num\ in \Cref{sec:effective} asks only for the existence of the estimate in \Alg.

\begin{theorem}[Projective surfaces]\label{thm:surf}
Let $T$ be a complex projective scheme of dimension at most two.
\begin{enumerate}
\item Under \Surf\ one has $\operatorname{Ent}(T)=E(T)(\C)$. In particular, Brody hyperbolicity, Kobayashi hyperbolicity and $E(T)=\varnothing$ are equivalent.
\item Under the numerical input \Num\ of \Cref{sec:effective}, algebraic hyperbolicity is equivalent to $E(T)=\varnothing$, independently of \Surf.
\item Under \Alg, the algebraic condition is decidable from exact equations, and under \Alg\ and \Surf\ so are the two analytic conditions. If every two-dimensional component is of general type, \Alg\ also gives the finite list of all integral curves of geometric genus zero or one.
\end{enumerate}
\end{theorem}

Here and throughout, a parameter supplied to an algorithm is given over an explicitly presented finitely generated field. A complex approximation to its coordinates would not determine the requisite algebraic relations.

\begin{corollary}[The full surface parameter locus]\label{cor:surfaces}
For $d\ge5$ let $B_d$ parametrize smooth surfaces of degree $d$ in $\PP^3$. The locus in $B_d$ of surfaces containing no integral curve of geometric genus zero or one is a nonempty Zariski open set defined over $\Q$. One can compute its complement and find a rational parameter in the open set. Under \Surf\ this open set is exactly the Kobayashi hyperbolic locus.
\end{corollary}

For this computation we only need the smooth surface case of the hypersurface cutoff in \Cref{prop:cutoff}. Adjunction supplies the general-type test in advance. We give the reduction in \Cref{sec:cut} and explain in \Cref{sec:applications} how it treats the special parameters left over from a generic calculation.
The statement on a general surface of degree $d\ge5$ is also in~\cite[v3, Theorem~1.4]{GHX}. Our output gives equations for the incidence with a marked point over the whole smooth parameter space.

\subsection{Proof strategy}

The key distinction in the algorithm is between a closed subset on which we still have work to do and a closed subset that we can include in the answer.
For example, consider a smooth surface with big log canonical class and suppose we can certify \eqref{eq:positive} off a finite union of curves.
A discarded irreducible curve can itself have positive log canonical degree.
We retain the boundary. For each curve not contained in it we test the log canonical degree on the normalization, retaining the curve exactly when this degree is nonpositive.
In arbitrary dimension the same step needs both a dense open with a certified coefficient and a decision procedure for bigness.

\paragraph{How to obtain the open.}
The geometric argument of \cite[Proposition~14.2]{V} has a useful intermediate conclusion.
For a smooth embedded pair of log general type there is a degree $d_0$ such that a marked image satisfies a positive estimate unless it lies in a proper section cut out by a form of degree at most $d_0$.
The union of all such sections usually fills the target.
For instance, as the hyperplane varies, every point of a surface lies on a hyperplane section.
Even so, the \emph{individual fibers} in the family of sections have smaller dimension.

We follow all those fibers at once.
More generally, keep a family $Z\subseteq X\times B$ of possible containers for an image, inside a fixed smooth target $X$.
When the family sweeps out $X$, differential forms from $X$ make the resolved generic member of a dominating component of the family of log general type.
We compute a new cutoff for that member over a parameter open.
We then form the incidence of \emph{all} its small sections and project the incidence back into the fixed target.
Each new fiber has lost a dimension, although the space of equations may have many more parameters.
Parameters omitted by shrinking are processed with the old family, where the number of parameters has decreased.
The two moves decrease the lexicographic pair
\[
                  \bigl(\max_{u\in B}\dim Z_u,\ \dim B\bigr).
\]
When a family fails to sweep out $X$, we can afford to set aside the closure of its entire image.
The finitely many sets put aside in this way leave a dense open.
This replaces the stabilization of closures of counterexamples in \cite[\S14.6]{V} by operations on given equations.

\paragraph{Computing a degree before taking reductions.}
A logarithmic Witt jet polynomial of negative twist over a reduction modulo $p$ can vanish on every jet coming from a given subvariety.
The remedy in \cite[\S\S12--14]{V} is to differentiate in finite projection coordinates and to control where all small derivatives can vanish.
Two numerical choices have to precede the construction of the incidence families.
First, we bound the cohomological cost of each line quotient in a filtration by using a finite collection of hyperplane intersections.
A simplex moment estimate and a rational mesh bound then choose the jet length and the scale of the twist.
Second, we extract a multivariable degree recursion from the proof of \cite[Lemma~3.4]{ABC}.
Together with the pole estimates of \cite[Lemma~14.3]{V} this gives $d_0$ and the coefficient by rational arithmetic.
The prime used to prove a numerical inequality may depend even on the particular intersection number being tested.
The algorithm never waits for a prime that works for all maps.

\paragraph{Deciding which closed sets to retain.}
Searching for sections witnessing bigness gives only a positive test.
A negative intersection on a modification detects classes outside the pseudoeffective cone, leaving the boundary of the cone untreated.
For log canonical classes, \GM\ supplies a finite comparison with a globally generated system after passing to a multiple.
The dimension of its image resolves the boundary case as well.
The decision algorithm alternates the searches for a negative intersection and for the comparison.
It need not execute a minimal model program.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 mathbox/.style={draw=source!65,fill=source!4,rounded corners=1.6pt,align=center,
 text width=39mm,minimum height=12.5mm,inner sep=3pt},
 geom/.style={mathbox,draw=citation!75,fill=citation!4},
 via/.style={-{Latex[length=1.9mm]},draw=ink!75,semithick}]
\node[mathbox] (jets) at (0,0) {Witt jets and a degree\\cutoff (\S\S\ref{sec:twist}--\ref{sec:transfer})};
\node[mathbox] (open) at (5.2,0) {Incidence recursion\\and a dense open (\S\ref{sec:incidence})};
\node[mathbox] (test) at (10.4,0) {Adjoint test with \GM\\(\S\ref{sec:cert})};
\node[mathbox] (pair) at (5.2,-1.96) {Exact exceptional locus\\of a pair (\S\ref{sec:exact})};
\node[mathbox] (fam) at (10.4,-1.96) {Equations on finitely\\many strata (\S\ref{sec:families})};
\node[geom] (cut) at (0,-1.96) {Low-genus curves on\\smooth surfaces (\S\ref{sec:effective})};
\node[geom] (spec) at (5.2,-3.92) {Specialization through\\a point (\S\ref{sec:special})};
\node[geom] (rel) at (10.4,-3.92) {Relative equations for\\empty boundary (\S\ref{sec:effective})};
\draw[via] (jets)--(open);
\draw[via] (open)--(pair);
\draw[via] (test.south west)--(pair.north east);
\draw[via] (pair)--(fam);
\draw[via] (jets)--(cut);
\draw[via] (spec)--(cut);
\draw[via] (fam)--(rel);
\draw[via] (spec)--(rel);
\end{tikzpicture}
\caption{Two uses of the cutoff. The general algorithm tests the pieces discarded by the incidence recursion. For a smooth surface known to be of general type, the cutoff bounds the degree of each exceptional curve directly. The separate argument in \S\ref{sec:relative} gives the qualitative equivalence of \Cref{thm:closed}.}
\label{fig:flow}
\end{figure}

\paragraph{Uniformity over parameters.}
The complete argument at the geometric generic point uses only a finite tree of algebraic data.
Each node that represents a family must remain correct for \emph{all} its auxiliary parameters after specialization.
For each finite requirement we project its failure set to the original parameter space before shrinking.
Only the numerical estimates for jets and marked maps are reused as theorems, applied afresh to the individual fibers.
This distinction is essential because the possible marked maps do not come in one prescribed family of finite type.

\paragraph{From strata to one closed set.}
For empty boundary, the locus obtained from all the strata is constructible.
A limit point of this locus can be approached along a curve in the total space. After a finite base change a witness through its generic point spreads out. Takayama's inequality controls each component of the limit, including the one through the marked point. This proves that taking the closure adds no new points to the answer.

There is a second route when only absolute nondensity is available. Following Abramovich and Voloch~\cite[Theorem~1.6 and \S3.1]{AV}, we compactify the base, resolve the family and choose a double cover of the base so that the new total space is smooth, projective and of general type. A proper exceptional set upstairs gives a closed subset $P$ containing the exceptions in each fiber on a smaller open. On such a fiber $T$, every witness lies in $P_T$ and remains a witness there, so
\[
                      E(T)=E((P_T)_{\red}).
\]
Iteration in smaller fiber dimension, together with recursion on the discarded parameters, produces the constructible set needed for specialization.
The same construction with the numerical estimate or its effective form gives the corresponding uniform conclusions.

\subsection{Relation to earlier work}

\paragraph{Geometric and arithmetic outputs.}
Abramovich and Voloch~\cite[Theorem~1.6]{AV} proved a containment statement over the base under geometric Lang. Van Bommel, Javanpeykar and Kamenova~\cite[Theorem~1.7]{BJK} express the all-subvarieties condition on the base as a countable intersection of open conditions. Here \Cref{cor:countable} records the positions of the exceptional points by a countable union of closed subsets of the total space. Under \GLang\ the union is itself closed, even in families with reducible fibers.
For log smooth pairs, Ascher, DeVleming and Turchet \cite[Theorem~1.2]{ADT} give a sufficient condition for all subvarieties outside the boundary to be of log general type, namely almost ampleness of the log cotangent bundle in their sense.
For empty boundary, \eqref{eq:curve} gives algebraic hyperbolicity modulo the computed exceptional locus when the ambient variety is of general type.
Javanpeykar and Kamenova \cite[Theorem~1.5]{JK} prove invariance of algebraic hyperbolicity under extension of algebraically closed fields of characteristic zero.
Van Bommel, Javanpeykar and Kamenova \cite[Theorems~1.23 and~1.24]{BJK} treat persistence and very general specialization of pseudo-algebraic hyperbolicity.
Here the finite stratification provides information for every geometric parameter, including those on the removed closed sets.

Theorem~A of \cite{V} computes a proper exceptional set for specified height data.
There are also quantitative arithmetic statements in the Lean development of Alp\"oge and collaborators in the rewriting by Sernau with Claude \cite{Lean}.
In \texttt{lang\_vojta\_special\_set}, a point outside the boundary in the specified chart either satisfies a height bound or lies on a positive-dimensional variety of controlled presentation failing a log general type condition.
The statement \texttt{bombieri\_lang\_uniform\_cover} gives a bounded cover of rational points in its affine setting by varieties that do not dominate a positive-dimensional variety of general type.
The cover may depend on the field and may include points.
Neither arithmetic output specifies the union in \eqref{eq:union} over all geometric subvarieties.
The geometric algorithms use no arithmetic height inequality or arithmetic finiteness assertion. Only the separate observation in \Cref{sec:arith} invokes arithmetic finiteness.

\paragraph{The degree and dimension tests.}
The splitting and averaging in the Witt argument have antecedents in Demailly's curvature averages \cite[(2.18)--(2.19)]{Dem} and Cadorel's treatment of Hasse--Schmidt jets \cite[\S5.2.1 and Lemma~5.2.8]{Cad}.
For ordinary logarithmic jets see Dethloff and Lu \cite[\S1.1]{DL}.
We give the geometric Witt calculations needed here, including the pole calculation in \applink{app:poles}, with their sources indicated at each step.
They are drawn from the Vojta and abc preprints.
The computations in these jet estimates are independent of \GM.

Yasuda \cite[Propositions~10.6, 10.11 and Remark~10.12]{Yas} studied semidecision of failure of pseudoeffectivity and the role of nonvanishing and abundance in deciding positivity of canonical bundles.
Our use of movable curves follows that line of work.
The additional comparison in \eqref{eq:comparison} also detects the dimension of the semiample image.
For each fixed dimension, the birational boundedness theorem of Hacon, McKernan and Xu \cite[Theorem~C]{HMX} supplies a common pluricanonical degree for log canonical pairs of log general type with coefficients in $\{1\}$.
Given such degrees in all dimensions up to a prescribed bound, one could test bigness by checking the dimension of the image of a single linear system on each resolution.
Our algorithm needs no table indexed by dimension and also returns the log Kodaira dimension in the non-big case.
Its use of two complementary searches is related to the numerical equivalence test of Poonen, Testa and van Luijk \cite[Lemma~8.20]{PTvL}.

\paragraph{Organization.}
\Cref{sec:exact,sec:cert} give the recursion and the test for log Kodaira dimension.
\Cref{sec:incidence} reduces the dense-open construction to the cutoff proved in \Cref{sec:twist,sec:projection,sec:transfer}.
\Cref{sec:families} specializes the computation of a pair.
\Cref{sec:special,sec:relative} prove the geometric equivalence independently of that algorithm.
\Cref{sec:effective} brings the two arguments together.
\Cref{sec:surfaces,sec:applications} treat entire curves, hyperbolicity and complete intersections.

\section{From a dense open to the exact locus}\label{sec:exact}

We work first over $k=\overline K$, recording finite extensions of $K$ over which the data are defined.
Results about maps are required over every algebraically closed extension of $k$.
Two subroutines suffice.
Their separation in \Cref{fig:flow} will also let us identify precisely where we use \GM.

\begin{proposition}[Adjoint test]\label{prop:adjoint}
Assume \GM. Given a smooth integral projective $T$ with reduced \snc\ divisor $\Delta$, we can compute $\kappa(T,J(T,\Delta))$.
\end{proposition}

\begin{proposition}[Dense open]\label{prop:dense}
Given such a pair with $J(T,\Delta)$ big, $\dim T>0$ and a very ample $A$, we can compute a proper closed subset $P\subsetneq T$ containing $\Delta$ and a rational $\gamma>0$.
For every marked map $g:(W,S_W)\to(T,\Delta)$ generically finite onto a positive-dimensional image not contained in $P$, we have
\[
                        K_W+S_W-\gamma g^*A
                        \quad\text{pseudoeffective}.
\]
This holds after every algebraically closed field extension.
\end{proposition}

The second proposition works on a promise of bigness.
The first tells us when the promise holds.
Neither proposition has to recognize whether a given point lies on some exceptional subvariety.

\subsection{Numerical conventions and lifting}

We use the following basic facts about divisors.
A rational class on a smooth projective variety is big precisely when it lies in the interior of the pseudoeffective cone \cite[p.~380]{ELMNP}.
In particular, $L$ is pseudoeffective exactly when $L+\epsilon A$ is big for every rational $\epsilon>0$ and one fixed ample $A$.
The equivalent section growth criterion for bigness shows that both properties are invariant under extension of algebraically closed fields.
Indeed cohomology commutes with field extension \cite[Tag~\stacks{02KH}]{Stacks}.
For the same reason the dimension of each complete linear system's image, and hence the Iitaka dimension, is unchanged.
One can see the first assertion about images directly by using the kernels of the multiplication maps on all symmetric powers of the section space to define the closure of the image.
For the numerical facts one may descend the data to a finitely generated field and embed it into $\C$.
More explicitly, the section criterion for bigness over any field is equivalent to the existence of a positive multiple linearly equivalent to an ample divisor plus an effective one.
For a fixed very ample divisor, restriction to a general member costs only $O(l^{n-1})$ sections in degree $l$ on an $n$-fold, by bounding the restriction by powers of a sufficiently positive bundle.
This proves the implication from section growth, and the reverse follows by multiplying by the effective section.
The criterion for pseudoeffectivity follows also over any algebraically closed field by approximating with rational effective classes and using openness and numerical invariance of ampleness.
A pullback of an ample bundle by a morphism generically finite onto its image is nef and big, by restriction to the image and pullback of sections.
A pullback of a big divisor by a generically finite dominant morphism is big by the same argument.

\begin{lemma}[Change of model]\label{lem:lift}
The log plurigenera of a resolution with precisely the reduced inverse boundary are independent of the resolution.
Suppose $e:T\to X$ is projective, $T$ is smooth integral, $\Delta=(e^{-1}D)_{\red}$ is \snc, and $f:(V,S)\to(X,D)$ has a rational lift to $T$.
On a resolution $p:W\to V$ of the lift write $g:W\to T$ for the induced morphism.
One can choose the resolution and a marking $S_W$ for $g$ so that for any $A$ with $A-e^*H$ globally generated and any rational $\gamma>0$,
\[
 K_W+S_W-\gamma g^*A\ \text{pseudoeffective}
 \quad\Longrightarrow\quad
 K_V+S-\gamma f^*H\ \text{pseudoeffective}.
\]
\end{lemma}

\begin{proof}
Resolve the graph and principalize the inverse image of $S$.
We may take $S_W$ to be the reduced total inverse of $S$.
It contains the support of $g^{-1}\Delta$ since $eg=fp$.
Local equations for $S$ pull back to units times monomials in local equations for $S_W$.
Taking determinants of logarithmic differentials thus gives
\begin{equation}\label{eq:bir}
                K_W+S_W\sim p^*(K_V+S)+R,\qquad R\ge 0,
\end{equation}
where $R$ is $p$-exceptional.
Indeed the determinant is invertible over the isomorphism locus, which contains every codimension-one point downstairs since $V$ is normal.
For every $l\ge 0$ we have $p_*\OO_W(lR)=\OO_V$.
A rational function allowed poles only along $R$ over an open set is regular at all height-one points of that open set, hence regular there.
The projection formula identifies the section spaces.
On a common resolution of two models of a subvariety the reduced total inverse boundaries coincide, proving the first assertion.

For the second, add $\gamma g^*(A-e^*H)$ to the class upstairs.
By \eqref{eq:bir} this gives a pseudoeffective class $p^*L+R$ for $L=K_V+S-\gamma f^*H$.
For ample $B$ on $V$, adding $\epsilon p^*B$ makes the class big.
The same equality of section spaces in divisible degrees makes $L+\epsilon B$ big.
Let $\epsilon$ decrease to zero.
This is the transfer in \cite[\S14.1]{V}.
\end{proof}

\subsection{The algorithm and its stopping rule}

\begin{proof}[Proof of \Cref{thm:main} from \Cref{prop:adjoint,prop:dense}]
Use $H=\OO_X(1)$ if no polarization is requested.
Maintain a list of subvarieties to be included in the answer, initially just $D$, and a list of positive rationals, initially empty.
Starting with $Y=X_k$, process integral closed subsets of $X_k$ as follows.
\begin{enumerate}[label=\arabic*.]
\item Stop this branch if $Y\subseteq D_k$ or $\dim Y=0$. Otherwise compute a projective resolution $i:T\to Y\hookrightarrow X_k$ with reduced inverse boundary $\Delta$ a simple normal crossings divisor.
Use \Cref{prop:adjoint} to compute $\kappa_D(Y)$.
\item If $\kappa_D(Y)<\dim Y$, put $Y$ on the inclusion list and stop this branch.
\item If $\kappa_D(Y)=\dim Y$, choose a very ample $A$ on $T$ with $A-i^*H_k$ globally generated.
Apply \Cref{prop:dense} to obtain $P_T,\gamma_Y$ and retain $\gamma_Y$.
Let $O_Y$ be a specified dense open in $Y$ over which $i$ is an isomorphism.
Set
\begin{equation}\label{eq:open}
                  U_Y=O_Y\setminus\bigl(D_k\cup i(P_T)\bigr).
\end{equation}
Process all irreducible components of $Y\setminus U_Y$.
\end{enumerate}
The image $i(P_T)$ is closed by properness and has dimension less than $\dim Y$, so $U_Y$ is dense.
Only the last step produces children, each of strictly smaller dimension.
The finite operations and searches for resolutions and embeddings are detailed in \Cref{sec:cert}.
For $\dim X=0$ return $E'=\varnothing$, log Kodaira dimension zero and $b=1$, and stop.
Otherwise the root returns the requested dimension.
Take the reduced union $E'$ of the inclusion list and, when the root is of log general type, the minimum $b$ of the retained coefficients.
In that case the list of coefficients contains the root coefficient.
For a positive-dimensional root of log general type all the added subvarieties lie in the root complement $X_k\setminus U_{X_k}$, which also contains $D_k$.

\paragraph{Correctness over extensions.}
Consider any algebraically closed extension $k'/k$.
The boundary is included by definition.
Each variety recorded at a non-big node remains integral and the test for failure of bigness is unchanged, so $E'_{k'}\subseteq E_{k'}(X,D)$.
Consider an integral positive-dimensional $W\subseteq X_{k'}$ meeting the complement of $E'_{k'}$.
There is a node $Y$ with
\[
                 W\subseteq Y_{k'},\qquad
                 W\cap (U_Y)_{k'}\ne\varnothing .
\]
In fact, whenever $W$ misses such an open it is contained in some child by irreducibility.
It cannot end at a point, in the boundary or in a recorded variety.
The dimension decrease forces the assertion.

Any marked map with image $W$ now lifts rationally to the corresponding $T_{k'}$.
The lifted image on a resolution meets the complement of $(P_T)_{k'}$, and it has the same dimension as $W$ because it agrees with $W$ over the isomorphism open.
\Cref{prop:dense,lem:lift} give \eqref{eq:positive} with $\gamma_Y$ and then with $b$, since $f^*H$ is nef.
Apply this to a resolution of $W$ with exactly the reduced inverse boundary.
The pullback of $bH$ is big, so adding it back proves that $W$ is of log general type.
This proves the reverse containment as well as the estimate for all marked maps.
The descent through the closed remainders follows \cite[\S14.7]{V}.

\paragraph{Equations over the input field.}
The finite output over $k$ is defined over some finite separable extension of $K$.
Its saturated radical ideal is invariant under conjugation by the intrinsic description \eqref{eq:union}.
For example, compute in a finite normal extension containing all coefficients, intersect the conjugate ideals and contract to $K$ by linear algebra or elimination.
Equivalently, the unique reduced Gr\"obner basis in a fixed monomial order is fixed by every conjugation and hence has coefficients in $K$.
The descended ideal extends to the ideal of $E'$.
Reduced finite-type schemes over the perfect field $K$ are geometrically reduced.
An arbitrary algebraically closed extension of $K$ contains a copy of $k$ over $K$, so the preceding argument gives the asserted equality there.
\end{proof}

\section{Finite data and the log Kodaira dimension test}\label{sec:cert}

We specify how to check witnesses given by equations, including in families.
The main search in this section will be over birational models.
A single witness certifies the Iitaka dimension, although its definition ranges over infinitely many linear systems.

\subsection{Finite presentations}\label{sec:finite}

We use classical Turing computability.
Input schemes are given by finite affine presentations and gluing maps, with embeddings for projective schemes.
Morphisms, line bundles and sections can be specified on finite covers by affine opens, using fractions with denominators invertible on the indicated opens.
For a line bundle we give transition functions satisfying the cocycle identities.
The ampleness of an input line bundle is a promise.
The algorithms have no asserted complexity bound.

\paragraph{Coefficient fields.}
As in \cite[\S7.1]{PTvL}, all computations have finite coefficient descriptions.
Arithmetic and equality in a finite extension of a rational function field reduce to polynomial arithmetic and linear algebra.
Finite extensions of the current field can be enumerated as finite simple extensions of the original rational function field together with an embedding of the current field.
Irreducibility over the rational function field reduces by Gauss's lemma to factorization over $\Q$ in several variables.
For instance one may clear contents and use a Kronecker substitution with radix larger than each individual degree.
Every factor has the same individual degree bounds, so it suffices to decode the divisors of the univariate polynomial and check division.
For the univariate factorization it suffices to use elementary coefficient bounds on the complex absolute values of roots and the integral leading coefficient to bound the coefficients of primitive factors.
Thus the enumeration covers every finite set of algebraic coefficients in a common extension.
When we pass to a function field of an integral parameter variety we can select a maximal algebraically independent subset of affine coordinates by elimination, and find a primitive element and the expressions for the other coordinates by finite field computations or enumeration of the identities.
Over an algebraic closure every finite calculation takes place in such fields.

\Needspace{9\baselineskip}
\begin{lemma}[Finite tests]\label{lem:finite}
The following operations are effective over the fields just described.
For fixed presentations with parameters, the indicated tests on geometric fibers give computable constructible conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We can compute projections of constructible sets, closures, dimensions, and tests of set equality, irreducibility of supports, geometric integrality, smoothness and normal crossings with specified components.
We can decompose a closed set over an algebraic closure.
\item We can verify finite presentations of morphisms, isomorphisms on specified opens, subbundle flags, generating sections, divisor relations, and embeddings with inverses onto given closed subschemes.
We can compute intersection numbers of given line bundles on smooth projective fibers and check finite graded free resolutions used to bound cohomology.
\item Given finitely many such tests over finite-type auxiliary spaces over an integral base, we can find a nonempty open of the base on which they hold at every geometric auxiliary parameter if they hold at all auxiliary parameters over the geometric generic point.
\end{enumerate}
\end{lemma}

\begin{proof}
We give details because an algorithm for the generic fiber alone would not suffice for \Cref{thm:family}.

\paragraph{Field operations and specialization.}
For point sets use quantifier elimination for algebraically closed fields.
One implementation projects one variable at a time after writing a Boolean combination as a disjunction of equations and inequations.
For the eliminated variable use degrees and Euclidean division on the univariate equations, branching on zero leading coefficients.
If there are equations not identically zero, their gcd must have a root outside the zero set of the product of the inequations.
For a gcd of positive degree $d$, this is equivalent to its failure to divide the $d$-th power of that product.
If all equations vanish identically, a nonzero product suffices by infinitude of the field.
Negation handles universal quantifiers.
This works on affine charts and hence on projective charts.

For ideals and modules use Gr\"obner bases, elimination, saturation and syzygies, as in \cite[\S\S1--2]{EHV}.
For the general theory of varying reduced bases see Wibmer \cite[Theorem~11]{Wib}.
We only need a finite partition adapted to the calculations in hand.
One computes closures of locally closed sets by saturation and dimensions from initial ideals.
For a finite list of computations over an integral parameter base, do them in the function field.
Keep the nonzero coefficients and denominators needed for the same leading terms, the reductions of critical pairs and the expressions of the old and new generators in each other.
After removing their zeros the computations hold fiberwise, including in elimination orders.
Kernels, images and exactness of given complexes of graded modules are covered by module elimination and membership tests.
Iterate on the closed complement, which has smaller dimension.
For reducible bases take a disjoint refinement by integral pieces.
This also computes dimensions of locally closed sets by taking their fiberwise closures.
The procedure requires only decomposition over the given field or over finite extensions.
We explain a geometric version next.

\paragraph{Components and reducedness.}
If equations of degrees $d_i$ define a projective set, put $L=\prod_i\max(1,d_i)$.
Successive intersection with one hypersurface at a time bounds the sum of the degrees of the distinct components by $L$.
At each step keep a component contained in the new hypersurface and apply the hypersurface degree formula to every other component.
The latter formula follows from the Hilbert polynomial difference for multiplication by the form on an integral component.
The affine version follows by homogenization and restriction to the affine open.

An integral projective set of dimension $s$ and degree $d$ can be separated from a point outside it by a form of degree at most $d$.
For codimension one use its equation.
Otherwise project to $\PP^{s+1}$ from a linear center disjoint from the join of the point and the set, possible since the join has dimension at most $s+1$.
The projection is finite on the set since it pulls the hyperplane bundle back to an ample bundle, and the point misses its image.
The image is a hypersurface of degree at most $d$ by intersecting with general hyperplanes.
Pull back its equation.
For an affine component use its projective closure.
Consequently a nonempty support is reducible exactly when a product of two polynomials of degrees at most $L$ vanishes on it while neither factor does.
For the forward implication partition the components into two groups and separate each group from a point of the other by multiplying the individual separating equations.
For the reverse implication use irreducibility.
This is a bounded first-order test.
One may compute components by finding such a pair over a finite extension, splitting, and repeating on the two proper closed subsets, deleting redundancies.
Noetherianity and finite branching ensure termination.
Components over the original perfect field can be obtained by grouping conjugates in a common finite normal extension.
Radical ideals can be computed by \cite[\S2]{EHV}, followed in projective space by saturation at the irrelevant ideal.
For all these operations the component search itself uses just the bounded test and enumeration, without a prior stratification by dimension.

With several charts a nonempty support is irreducible precisely when the nonempty charts are irreducible and meet pairwise.
For a scheme with irreducible support of known dimension, compute its smooth open by the Jacobian criterion.
On a nonempty affine chart with ideal $I$ let $g_1,\ldots,g_l$ define principal opens covering this smooth locus within the chart.
The chart is reduced exactly when the smooth open is nonempty and
\[
                         I=\bigcap_{j=1}^l (I:g_j^\infty).
\]
Indeed, the right side defines the scheme-theoretic closure of that open and is radical.
Conversely a reduced irreducible scheme over a perfect field has dense smooth locus.
Use this on the nonempty charts of a geometrically irreducible support.
For smoothness of a general scheme, test the Jacobian rank on the part of each component away from the others, using the original scheme equations.
At intersections of distinct components smoothness fails.
In families the geometric components of a generic support can be spread on a finite cover as described below, keeping their dimensions, irreducibility, noncontainments and union by the preceding tests.
Repeat on the closed remainder.
For an \snc\ presentation verify that the listed smooth distinct prime divisors give the required support and that every intersection of $i$ of them is empty or smooth of codimension $i$ scheme-theoretically.
Equivalently check independence of the differentials of the boundary equations through each point.
We always allow finite extensions to separate components first.

\paragraph{Maps and numerical data.}
Check regular formulas and their inverses on affine charts by ideal membership after localization.
Check covers and nonvanishing on supports, but identities on schemes in their coordinate rings.
In particular we require explicit regular inverses over the specified isomorphism opens.
A claimed very ample system is checked by an isomorphism onto a given closed image with the line bundle identification.
A subbundle flag is certified by locally adapted frames and their invertible changes.
Generation is a rank condition.
Effective Cartier divisors are given by local nonzerodivisors and unit changes on overlaps.
The nonzerodivisor condition is an ideal quotient test.
Equalities and inequalities of such divisors are checked by units and divisibility, and linear equivalence by an isomorphism of line bundles.
Thus multiplicities need not be inferred from point sets.
On charts with a chosen invertible Jacobian minor we compute differential frames by implicit differentiation.
Determinants of their transition matrices present the canonical bundle, and adjoining inverses of the local boundary equations gives the log canonical bundle.

A given line bundle on a projective variety is a difference of two very ample ones, by twisting by a sufficiently high power of an embedding bundle.
Enumerate powers and embeddings with witnesses until found.
For intersection numbers expand multilinearly and intersect general members of the very ample systems successively.
Choose sections avoiding the associated components at each step.
On smooth varieties proper successive cuts are Cohen--Macaulay of the expected dimension.
The final length is computed by the Hilbert polynomial.
For use in families retain these specific cuts, dimension tests and length computations.
In computing cohomology bounds below, sheafify a graded free resolution over the polynomial ring of an ambient projective space.
Such resolutions can be computed by syzygies and minimal homogeneous generators, terminating by Hilbert's syzygy theorem.
Checking their exactness before sheafification suffices.
All choices in this paragraph are made once at the generic point when a uniform calculation is needed.
The tests on the chosen data then have the specialization property above.

\paragraph{All auxiliary parameters.}
Take the constructible failure set of each test within its auxiliary parameter space and project to the base.
The resulting constructible set has closure missing the generic point if the test holds for all geometric parameters there.
Delete the union of these finitely many closures.
This proves (c), including for auxiliary spaces which are not proper.
\end{proof}

\paragraph{Spreading and searches.}
Whenever data are chosen over the geometric generic point of an integral base $B$, the finite list of coefficients belongs to a finite extension of its function field.
Over a dense affine open write a primitive element with monic minimal polynomial after clearing denominators.
Its spectrum gives an integral finite free surjective cover, \'etale after inverting the discriminant.
Spread the presentations on the cover, shrinking by \Cref{lem:finite}.
The finite image of any deleted proper closed subset of the integral cover is proper closed.
Removing it downstairs keeps the cover surjective and all remaining lifts good.
Every parameter over an algebraically closed field then has a lift over that very field.
The same procedure applies to a tower by treating the covers in reverse order.
This uses only explicit finite algebras and elimination.

There is a minor point about constants in nested generic computations.
For an integral auxiliary base $B'$ over $k=\overline K$ descend its finite presentation to a geometrically integral model $B'_0$ over a finite extension $K_0/K$ containing all constants used so far.
The extension $k(B')/K_0(B'_0)$ is algebraic, so the two fields have a common algebraic closure.
We can therefore compute over the finitely generated field $K_0(B'_0)$.
The resulting cover may split upon extending the constants to $k$.
Use geometric decomposition to choose a dominating integral component, restricting to an open if necessary.
One may choose the component compatible with the coefficient embedding of the generic data, or transport all the data by conjugacy over $K_0(B'_0)$.
The finite map on this component is still surjective, and a proper closed subset of it has proper image.
In particular the shrinkings on this component remain valid downstairs.

For constructive resolution and principalization see Bierstone and Milman \cite[Theorems~1.6 and~1.10]{BM}.
For our search we use the existence theorem of Temkin \cite[Theorem~1.1.11]{Tem}.
For an integral variety and a proper closed center the resulting sequence of blowups is projective and preserves a dense open.
The reduced support of the principalized inverse image is \snc.
Enumerate embedded smooth projective sources, morphisms, the inverse maps over dense opens and the boundary components until the finite checks pass.
This works also for graph resolutions used in \Cref{lem:lift}.
For $A-i^*H$ in the main algorithm, a high power of any embedding bundle serves as $A$ by eventual generation after ample twisting \cite[Tag~\stacks{01Q3}]{Stacks}.
This search works with any given $H$. Its ampleness is used in the final bigness argument of \Cref{sec:exact}.

\subsection{Two certificates for the adjoint}\label{sec:adjoint}

Let $T$ be smooth integral and projective of dimension $n>0$, with $\Delta$ reduced \snc, and put $J=J(T,\Delta)$.
We use the following precise consequence of \GM\ over $\C$ when $J$ is pseudoeffective.
On a smooth projective common resolution $p:W\to T$, $q:W\to Y$ of a good model there are an integer $m>0$, a generated line bundle $N$ on $Y$ and an effective integral $q$-exceptional divisor $R$ on $W$ such that
\begin{equation}\label{eq:comparison}
                           mp^*J\sim q^*N+R .
\end{equation}
Indeed, \cite[Theorem~11.1, Lemma~2.2 and the proof of Proposition~2.5]{G} give a $\Q$-factorial model and the equality before clearing denominators with effective $q$-exceptional difference.
The transformed boundary is rational, including the coefficient one on extracted primes.
For a rational adjoint the real semiample expression can be rationalized.
Write it using pullbacks of finitely many ample Cartier divisors with positive real coefficients and a finite real combination of principal divisors.
Equating coefficients of the finitely many primes involved gives a rational affine system.
Its rational solutions are dense in the real solution space, so the strict positivities can be retained.
A further multiple makes the pullbacks generated and clears the comparison denominators.
We need no bound on that multiple.

\begin{proof}[Proof of \Cref{prop:adjoint}]
In dimension zero return zero.
Otherwise alternate two enumerations, carrying out finite tests on each proposed witness.

\paragraph{A negative intersection.}
Seek a smooth projective integral modification $p:W\to T$ and $n-1$ very ample divisors $A_i$ such that
\begin{equation}\label{eq:negative}
                         p^*J\cdot A_1\cdots A_{n-1}<0 .
\end{equation}
For $n=1$ this is the degree test.
Such a witness rules out every effective multiple of $J$, so return $-\infty$.
If $J$ is not pseudoeffective over $\C$, movable curve duality of Boucksom, Demailly, P\u{a}un and Peternell \cite[Theorems~2.2 and~2.4]{BDPP} guarantees this witness.
Indeed the test cone is generated up to closure by pushforwards of complete intersections on modifications.
A strict negative inequality on the cone holds on at least one such generator, and ample divisors can be replaced by very ample multiples.

\paragraph{A semiample comparison.}
Seek \eqref{eq:comparison} with $p,q$ projective birational morphisms, $W$ smooth integral projective and $Y$ integral projective.
Test $\dim q(\Supp R)\le n-2$, with the empty set of dimension $-\infty$.
Require a generating list for $N$.
Return the dimension of the image of $Y$ under this list.

The test remains sound without checking normality of $Y$.
Factor $q$ through the finite normalization $\nu:Y^\nu\to Y$, using normality of $W$ \cite[Tag~\stacks{035E}]{Stacks}.
The support of $R$ still maps to codimension at least two.
The height-one argument of \Cref{lem:lift} now gives, for every $l\ge1$,
\[
                 H^0(T,lmJ)\simeq H^0(Y^\nu,l\nu^*N),
\]
with the same ratios of nonzero sections in the common function field.
Passing to a multiple does not change Iitaka dimension, since the products of the sections of any system give its Veronese map as a subsystem in the multiplied degree.
To compute the dimension on $Y^\nu$, factor the morphism defined by the pulled-back list as
$Y^\nu\to Z\xrightarrow{a}\PP^r$ by Stein factorization \cite[Tag~\stacks{03H0}]{Stacks}.
The first map has direct image of its structure sheaf equal to $\OO_Z$ and $a$ is finite.
Thus the section spaces on the right are those of the powers of the ample bundle $a^*\OO(1)$ on $Z$.
Their Iitaka dimension is $\dim Z$, the image dimension of the original list.
This proves the returned value even when the generating list is incomplete.
Existence for pseudoeffective $J$ follows from \GM\ in the form just explained.

\paragraph{Why enumeration suffices.}
Embed the algebraic closure of the finitely generated coefficient field in $\C$.
The alternatives above exhaust the possibilities there.
A complex witness uses only finitely many coefficients.
Over the algebraic closure of the input field take the integral finite-type parameter scheme generated by those coefficients and spread the witness.
The finite conditions of \Cref{lem:finite}, including the actual intersection, the comparison isomorphism, the image dimension and the exceptionality condition, hold at its geometric generic point.
They hold on some nonempty open, which has a point over the algebraic closure of the input field.
That point supplies a witness defined over a finite extension encountered by the algorithm.
Conversely each accepted witness remains sound after extension.
Thus one search terminates and its output is correct.
\end{proof}

\section{Recursing on families of possible images}\label{sec:incidence}

We now prove the dense-open subroutine.
We reduce it to a degree cutoff, proved in \Cref{sec:twist,sec:projection,sec:transfer}.
Throughout this section $X$ is smooth integral projective over $k=\overline K$, $D$ is reduced \snc, $K_X+D$ is big, and $H$ is very ample.
All geometric points, forms and maps may be taken over arbitrary algebraically closed extensions of $k$.

\begin{proposition}[Computable hypersurface cutoff]\label{prop:cutoff}
Let $(T,\Delta)$ be a smooth integral projective pair with reduced \snc\ divisor, $n=\dim T>0$, $K_T+\Delta$ big and $A$ the hyperplane class of a given embedding.
One can compute $d_0\in\Z_{\ge1}$ and $\beta\in\Q_{>0}$ such that the following holds.
Let $g:(W,S_W)\to(T,\Delta)$ be a marked map generically finite onto a positive-dimensional image.
If every form of degree at most $d_0$ vanishing on $g(W)$ vanishes on $T$, then
\begin{equation}\label{eq:cutoff}
                    K_W+S_W-\beta g^*A
                    \quad\text{is pseudoeffective}.
\end{equation}
The computation uses a finite list of data with the tests of \Cref{lem:finite}.
For an embedded family over an integral base with the stated geometric generic fiber, it computes a nonempty base open on which the same constants work for every geometric fiber.
Auxiliary data can be supplied on a finite surjective cover of that open.
\end{proposition}

This formulation includes the production of the open and of the constants in the situation of \cite[Proposition~14.2]{V}.
We use it for resolved members of a moving family, even when the original inputs consist of a single pair.

\subsection{A recursion with a fixed target}

Let $B$ be a reduced scheme of finite type and $Z\subseteq X\times B$ a closed subset.
We refer to $Z_u$ as a container for any closed image contained in it.
No irreducibility or flatness of $Z\to B$ is required.

\begin{lemma}[Families in a fixed target]\label{lem:containers}
One can compute a proper closed $P\subsetneq X$ and a rational $\gamma>0$ such that for every geometric parameter $u$ and every marked map $f:(V,S)\to(X,D)$ generically finite onto a positive-dimensional image $W$,
\begin{equation}\label{eq:familytask}
 W\subseteq Z_u,\quad W\not\subseteq P
 \quad\Longrightarrow\quad
 K_V+S-\gamma f^*H\quad\text{is pseudoeffective}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of \Cref{prop:dense} assuming \Cref{lem:containers}]
Take $B$ to be a point and $Z=X$ with the given embedding.
If necessary adjoin $D$ to $P$.
The resulting closed set is proper by irreducibility.
\end{proof}

Two properties simplify the recursion.
First, answers for finitely many covering families can be combined by taking the union of their $P$'s and the minimum of their coefficients.
The union is proper because the fixed target is integral, and decreasing a coefficient preserves the assertion because $f^*H$ is nef.
Second, containment in a union of finitely many closed subsets of a fiber implies containment in one of them for an integral image.
Thus it suffices to cover each container by whole closed members of new families.
We will not need any parameter space for all marked maps.

\subsection{Why the generic member has big log canonical class}

\begin{lemma}[Dominating family]\label{lem:sweep}
Let $B'$ be smooth integral of dimension $t$, $T\to B'$ smooth projective with geometrically integral fibers of dimension $s>0$, and $e:T\to X$ dominant.
Suppose $\Delta=(e^{-1}D)_{\red}$ is relative \snc\ and $e$ on the geometric generic fiber $F$ is generically finite onto its image.
Then $K_F+\Delta_F$ is big.
\end{lemma}

\begin{proof}
We spell out the exterior product argument of \cite[\S14.6]{V}.
Write $n=\dim X$.
At the generic point of $T$, differentials from $X$ have rank $n$ by dominance in characteristic zero.
Their images in the relative cotangent space span all $s$ directions by separability and generic finiteness on the fiber.
Consequently $s+t-n$ differentials from $B'$ complete them to a basis on $T$.
Choose them rational on $B'$ and shrink so that they are regular.
Pullback of logarithmic differentials is regular because the boundary pulls back monomially.
Wedging with these additional differentials yields a generically nonzero homomorphism of line bundles
\[
                      e^*(K_X+D)\longrightarrow K_T+\Delta.
\]
Its restriction to $F$ is still nonzero.
The right hand line restricts to $K_F+\Delta_F$ tensored with the constant determinant line from the base.
We restrict the homomorphism of determinant lines, a step that keeps the contribution from the base even though base one-forms vanish as relative one-forms.

Write a multiple of $K_X+D$ as an ample divisor plus an effective divisor up to linear equivalence.
On $F$ the pullback of the first is big by generic finiteness.
The second pulls back to an effective divisor on $F$ because the generic point of $T$ avoids its support.
Thus the source line on $F$ is big, and the nonzero homomorphism proves the claim.
\end{proof}

\subsection{Construction and termination}

\begin{proof}[Proof of \Cref{lem:containers} assuming \Cref{prop:cutoff}]
The rank of a call is the lexicographically ordered pair
\begin{equation}\label{eq:rank}
                  (r,t)=\left(\max_{u\in B}\dim Z_u,\ \dim B\right).
\end{equation}
All dimensions are geometric.
For empty input or $r\le0$ take $P=\varnothing,\gamma=1$.
For a family whose projection to $X$ is not dense one can simply take the closure of that projection and $\gamma=1$.
These are finite tests by \Cref{lem:finite}.
Otherwise, within this call process the irreducible components of $B$ separately.
This initial separation does not call the recursion at unchanged rank.

\paragraph{Preparing one integral base.}
Take the reduced geometric generic fiber and decompose it.
After a common finite extension of the function field, spread the resulting components to closed families $Y\subseteq X\times B'$ on an integral finite cover of an open of the current base component.
Shrink so that $B'$ is smooth, every $Y$ has geometrically integral fibers of its generic dimension, and the union of the $Y_u$ is the old fiber on supports for every lift $u$.
The closures of the generic components are taken with integral total spaces.
The requirements just listed are effective by \Cref{lem:finite}.
If the generic fiber is empty one can take the list empty on the open where the old fiber is empty.
Here and below, when further choices require a finite cover we may first extend the common function field and spread the generic data together.

If $Y$ does not dominate $X$, include the closure of its image in $P$.
A family of relative dimension zero needs no further action.
For each remaining $Y$, of fiber dimension $s>0$, take a projective resolution of its geometric generic fiber principalizing the inverse boundary.
There is a further open and finite cover with data
\[
       T\xrightarrow{\pi}Y\subseteq X\times B',\qquad
       e=\operatorname{pr}_X\pi,\qquad
       \Delta=(e^{-1}D)_{\red}.
\]
Here $T\to B'$ is smooth projective with geometrically integral fibers,
$\Delta$ is relative \snc, and $\pi$ is an isomorphism over an open $O\subseteq Y$ dense in each fiber.
Use a finite list of relative Cartier components of $\Delta$ and spread the divisor identities for the pullbacks of the components of $D$.
Components absent on the generic fiber may be removed by shrinking.
Smoothness of the family and the required strata is obtained by keeping smooth charts over the base from the generic fiber and deleting the failure sets.
The inverse on $O$ and the full inverse image of $O$ are checked as maps of schemes.
These choices are effective since they only use the tests in \Cref{lem:finite} and the searches of \Cref{sec:finite}.

The generic fiber maps birationally onto the corresponding member of $Y$.
Dominance to $X$ persists on the total space after the base extension and restriction, since the extended generic member maps dominantly to the old generic member.
Consequently \Cref{lem:sweep} applies.
Choose an embedding over a base open with hyperplane bundle $A$ such that $A-e^*H$ is generated on each fiber.
For example use the graph of $e$ in the product of an initial relative embedding and the embedding by $H$, then the Segre embedding.
Apply \Cref{prop:cutoff} to the generic pair with this embedding, keeping the good open and the constants $d_0,\beta$.
All the shrinkings so far concern finitely many generic components.
Take a common nonempty open downstairs, deleting the finite images of the bad sets upstairs.

\paragraph{Parameters omitted by preparation.}
On the closed complement of that open in the current integral base component, call the algorithm on the restriction of the \emph{original} $Z$.
Its fibers have dimension at most $r$ and its base has dimension strictly less than $t$.
This handles all parameters lost in the preparation, including those at which a component splits or the fiber dimension jumps.
There is no need to extend a resolution across this complement.

\paragraph{Images missed by the isomorphism open.}
On the good cover call the algorithm on the closed family $Y\setminus O$ inside $X\times B'$.
Each fiber has dimension at most $s-1$.
Any remaining $W\subseteq Y_u$ meets $O_u$.
Its map then lifts rationally to $T_u$.
Resolving as in \Cref{lem:lift} gives a marked map $g$ with image $W'\subseteq T_u$ mapping onto $W$ and birational to it.
The map $g$ is generically finite onto $W'$.
If $W'$ lies on no proper section cut out by a form of degree at most $d_0$, then \Cref{prop:cutoff} followed by \Cref{lem:lift} gives \eqref{eq:familytask} with coefficient $\beta$.

\paragraph{All small sections.}
For each $1\le j\le d_0$, let $P_j$ consist of pairs $(u,[F])$ with $u\in B'$ and $[F]$ a projective class of degree-$j$ forms in the chosen relative embedding such that $F|_{T_u}$ is not identically zero.
This is open since $T\to B'$ is smooth and hence open, applied after base change to the space of forms to the locus $F(x)\ne0$.
It is computable by projection.
Form the incidence and its reduced image
\begin{equation}\label{eq:incidence}
 \begin{split}
      I_j&=\{(x,u,[F])\in T\times_{B'}P_j:F(x)=0\},\\
      Z_j&=(e,\mathrm{id}_{P_j})(I_j)\subseteq X\times P_j .
 \end{split}
\end{equation}
The incidence is projective over $P_j$, so its morphism to $X\times P_j$ is proper by the closed graph property.
Its image is closed.
On geometric points each fiber of the image is exactly the image of the corresponding fiber.
Indeed the map onto its reduced image from the reduced incidence is surjective and remains so after every base change.
Since $T_u$ is integral and $F|_{T_u}\ne0$, each incidence fiber has dimension at most $s-1$, and the same bound holds for each fiber of $Z_j$.
Recurse on $Z_j$ in the \emph{original} target $X$.
If $W'$ lies on the corresponding section, then all of $W$ lies in this fiber of $Z_j$.
No condition on the singularities of the section or the degree of its image is required.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Family passed to a child & Maximum fiber dimension & Base dimension\\
\midrule
Original family over discarded parameters & $\le r$ & $<t$\\
Complement of the isomorphism open & $\le s-1<r$ & unrestricted\\
Image of a proper section incidence & $\le s-1<r$ & unrestricted\\
\bottomrule
\end{tabular}
\caption{Every child decreases \eqref{eq:rank}. The relative dimension $s$ of a prepared component is at most $r$. The spaces of forms can have arbitrarily large dimension.}
\label{tab:rank}
\end{table}

\paragraph{Combining the answers.}
Take the union of the proper closed subsets returned by the children and the nondominant branches.
Take the minimum of $1$, all returned coefficients and every $\beta$ of the prepared components.
Each geometric parameter is either in a discarded branch or lifts to the good cover, and each integral image in its fiber is in at least one of the treated components.
The preceding cases prove \eqref{eq:familytask} by induction.
All calls have finitely many children and the rank strictly decreases as in \Cref{tab:rank}.
This proves termination.
\end{proof}

\paragraph{Data actually used for correctness.}\label{par:cert}
The dominance test and \Cref{lem:sweep} justify the search for a witness of bigness at a generic member.
Once that witness and the cutoff data are supplied, no dominance test is needed to use them.
Likewise, on a nondominant branch it suffices to exhibit a proper closed set containing the projected family.
This distinction will let us specialize the recursion without requiring that closures of images commute with specialization.

\section{A computable negative twist for logarithmic Witt jets}\label{sec:twist}

We begin the proof of \Cref{prop:cutoff}.
For the next three sections write $(X,D,H)$ for its embedded target, with $n=\dim X>0$, and $f:(V,S)\to(X,D)$ for the marked map under consideration.
The algorithm works in characteristic zero.
To prove its estimates we use reductions equipped with smooth lifts and relative \snc\ boundaries.
This section produces positive integers $m,T_0$ and $M\in\Q_{>0}$ with $MT_0$ integral, all independent of $f$.
For $p$ sufficiently large set
\begin{equation}\label{eq:scale}
           s=m+1,\qquad \lambda=T_0p^m,\qquad t=M\lambda .
\end{equation}
The goal is a nonzero section of energy at most $t$ and twist $-\lambda H$.
The choice of $T_0$ matters because the projection estimate will use $t/p^m$.

\subsection{Two weights and the symbol filtration}\label{sec:symbols}

We recall the ingredients of \cite[\S2.3]{ABC} and \cite[Lemmas~12.2, 12.4 and \S14.2]{V}.
Over $k_p=\overline{\F}_p$ use length-$s$ $p$-typical Witt vectors $W_s$ with slots numbered $0,\ldots,m$.
Write $[a]=(a,0,\ldots,0)$ and $V^i[a]$ for the pure vector supported in slot $i$ with entry $a$.
Here $V^i$ denotes Verschiebung.
On scalar polynomials in slots, assign slot $j$ two degrees
\[
                     \text{weight }p^j,\qquad
                     \text{energy }jp^j .
\]
We extend additively on monomials and take the maximum for a polynomial.
The zero slot has energy zero but weight one.

The ghost polynomials $\sum_{i=0}^j p^i x_i^{p^{j-i}}$ show that each slot of a Witt sum is homogeneous of its weight, and each slot of a product is bihomogeneous of that weight in the two sets of inputs.
In characteristic $p$ we also have
\begin{equation}\label{eq:pure}
     x=\sum_i V^i[x_i],\qquad
     V^i[a]V^j[b]=V^{i+j}[a^{p^j}b^{p^i}],
\end{equation}
with slots at least $s$ understood as zero.
The sum identity holds on ghost coordinates before reduction.
For the product one may check the polynomial identity over a perfect closure of $\F_p(a,b)$ using $p^i[c]=V^i[c^{p^i}]$ \cite[Theorem~2.13]{Rab}.
In particular the ideal $I_i$ of vectors vanishing in slots $<i$ satisfies $I_iI_j\subseteq I_{i+j}$.
Hence $I_1^{m+1}=0$, so a Witt vector is a unit if and only if its zero slot is a unit.
In a Witt sum the inputs to slot $j$ have levels at most $j$, so the energy is at most $jp^j$.
For products, distribute over pure vectors and use
$p^j(ip^i)+p^i(jp^j)=(i+j)p^{i+j}$.
Thus even a Witt polynomial of large ordinary degree has output slot $j$ of energy at most $jp^j$.

Let $(\mathcal X,\mathcal D)$ be a smooth lift with relative \snc\ boundary over $W_s(k_p)$, with special fiber $(X_p,D_p)$.
In lifted \'etale coordinates $z_1,\ldots,z_n$ with boundary $z_1\cdots z_l=0$, ordinary jets are the points of $\mathcal X$ over Witt rings, parametrized by their base and the positive slots.
This description follows from formal \'etaleness across the nilpotent ideal $I_1$ \cite[Tag~\stacks{00UR}]{Stacks}.
For the underlying Greenberg functor and its relation to arithmetic jets see \cite[(8.1)--(8.3) and Lemma~8.4]{BGA} and \cite[\S12.8]{Bor}.
For log jets take the polynomial algebra over the chart in independent variables $y_{ij}$, $1\le i\le n$, $1\le j\le m$.
The underlying ordinary jet is obtained by
\[
 \mathbf z_i=[z_{i0}](1,y_{i1},\ldots,y_{im})\quad(i\le l),
 \qquad z_{ij}=y_{ij}\quad (i>l,\ j>0).
\]
For $i\le l$ this gives $z_{ij}=z_{i0}^{p^j}y_{ij}$ even on the boundary, where the log variables remain free.
Give $y_{ij}$ energy $jp^j$ and let $\JJ_t$ denote the polynomials of energy at most $t$.
The log jet space is the relative spectrum of the full polynomial algebra $\bigcup_{t\ge0}\JJ_t$, glued as in the next lemma.

\Needspace{5\baselineskip}
\begin{lemma}[Logarithmic symbols]\label{lem:symbol}
The $\JJ_t$ glue to a vector bundle on $X_p$.
For a map of lifts with reduction $f_0:(V_p,S_p)\to(X_p,D_p)$ we have a natural map $f_0^*\JJ_t(X_p,D_p)\to\JJ_t(V_p,S_p)$ if each lifted target boundary equation pulls back to a unit times a monomial in lifted source boundary equations.
In ascending lexicographic order of the multidegrees $(u_m,\ldots,u_1)$ in the positive levels, their successive quotients are
\begin{equation}\label{eq:symbol}
       \bigotimes_{j=1}^m\Sym^{u_j}
       \bigl((F^j)^*\Omega^1_{X_p}(\log D_p)\bigr),
       \qquad \sum_j jp^j u_j\le t ,
\end{equation}
where $F$ is absolute Frobenius.
\end{lemma}

\begin{proof}
In ordinary coordinates the $j$-th slot of a lifted regular function $h$ has the form
\[
      \sum_i (\partial h_0/\partial z_{i0})^{p^j}z_{ij}
            +Q_j(z_{ia}:a<j).
\]
Indeed one can present an \'etale chart locally by polynomial equations with invertible auxiliary Jacobian, including a variable for $h$.
The kernel in passing from length $j+1$ to $j$ is square zero for $j>0$ and the action on it is through the $p^j$-th power of slot zero.
The equations for new slots are linear, with the auxiliary Jacobian raised entrywise to $p^j$.
Solving gives the displayed differential by implicit differentiation and preserves the energy bound by induction.

For a boundary equation pulling back to $v\prod_i z_i^{a_i}$, its normalized Witt vector is
\[
                  [v_0]^{-1}\mathbf v
                      \prod_i(1,y_{i1},\ldots,y_{im})^{a_i}.
\]
This is regular since $v$ is a unit.
Off the boundary the change of variables just rescales the positive slots, replacing the ordinary differential matrix by the logarithmic one in the level-$j$ terms, raised entrywise to $p^j$.
The identities, energy bound and composition rule extend by regularity.
Thus the change of level $j$ is linear in that level up to terms using lower levels.
In a monomial of fixed multidegree any use of a lower term strictly decreases the lexicographic multidegree, starting at the highest changed level.
This proves the filtration and \eqref{eq:symbol}.
\end{proof}

\subsection{Finite cohomological data in characteristic zero}

We prepare a list of algebraic data for the proof of the next lemma.
The list can be computed and spread by \Cref{lem:finite}.
All reductions in the lemma are required to retain these data.

\begin{lemma}[Negative twist]\label{lem:twist}
From the embedded pair one can compute $m,M,T_0$ in \eqref{eq:scale} so that on every reduction of sufficiently large characteristic retaining the list, and for every lifted pair as above inducing that reduction, there is a section
\begin{equation}\label{eq:jet}
                 0\ne\sigma\in H^0(X_p,\JJ_t\otimes\OO(-\lambda H)).
\end{equation}
\end{lemma}

Choose a smooth projective modification $\rho:X'\to X$ with a complete flag of subbundles of $\rho^*\Omega^1_X(\log D)$, whose line quotients are $L_1,\ldots,L_n$.
Resolve the graph of a rational section of the flag bundle to see existence.
Choose a very ample $A$ on $X'$ and find $d\ge1$ and $E\ge0$ with
\begin{equation}\label{eq:decomp}
            d\sum_{i=1}^n L_i=d\rho^*(K_X+D)\sim A+\rho^*H+E .
\end{equation}
Bigness guarantees success for this fixed twist, by bounding $A+\rho^*H$ above by a very ample bundle and using the section growth argument of \Cref{sec:exact}.
Write each $L_i$ as a difference of two very ample bundles and let $\mathcal L$ be the resulting list including $A$.

Make a tree of complete intersections starting at $X'$.
For each positive-dimensional node $Z$ and each $B\in\mathcal L$, choose a section cutting an effective Cartier divisor $Z_B$ of dimension $\dim Z-1$ on $Z$, and include it as a child.
Such sections exist by proper intersection, since the bundles are very ample and each node is Cohen--Macaulay.
The tree has depth $n$.
Compute $B_0\ge1$ bounding all $h^i(Z,\OO_Z)$, including the lengths at the leaves.
For example, for the sheafified graded resolution with terms $\mathcal F_a$ in homological degree $a$, use
\[
                  h^i(Z,\OO_Z)\le
                       \sum_{a\ge0} h^{i+a}(\PP^r,\mathcal F_a)
\]
by successive exact sequences.
The terms are direct sums of twists of $\OO_{\PP^r}$ \cite[Tag~\stacks{01XT}]{Stacks}.
This elementary upper bound suffices. For an exact computation of sheaf cohomology via Tate resolutions see \cite[Corollary~4.2]{EFS}.
Use the $A$-embedding at the root.
The twists there give a threshold after which $h^1(X',\lambda A)=0$.
Keep these resolutions, embeddings, proper cuts, the flag and \eqref{eq:decomp} in the list.
All bounds then persist upon specialization.

For a node of dimension $j$ and an integral combination $Q$ of restrictions from $\mathcal L$ of total absolute coefficient at most $l$, we have
\begin{equation}\label{eq:coh}
       h^i(Z,Q)\le B_j(1+l)^j,\qquad B_j=(2^{j+1}-1)B_0 .
\end{equation}
For $j=0$ this follows from length.
For $j>0$ start at zero and add or subtract one bundle at a time along a path of length at most $l$.
For adjacent twists $F,F+B$, the restriction sequence has last term $G=(F+B)|_{Z_B}$.
The absolute change in $h^i$ is bounded by $h^{i-1}(G)+h^i(G)$, where $h^{-1}=0$.
The upper twist in each step has a presentation of length at most $l$.
Induction gives the bound $B_0+2lB_{j-1}(1+l)^{j-1}$, which implies \eqref{eq:coh}.

Write $c(Q)=h^0(Q)-h^1(Q)$ and $|z|=\sum_i |z_i|$.
For the same restriction sequence,
\[
             c(F+B)-c(F)=h^0(G)-
               \rk\bigl(H^1(F+B)\to H^1(G)\bigr).
\]
For sufficiently large $\lambda$ at the root, $c(\lambda A)\ge \lambda^n/(2n!)$.
Indeed $h^1$ vanishes as above and pulling back forms via a finite linear projection to $\PP^n$ gives at least $\binom{n+\lambda}{n}$ independent sections.
Traverse at most $2|z|$ steps to add the differences representing $\sum_i z_iL_i$.
By \eqref{eq:coh} we obtain
\begin{equation}\label{eq:error}
 c\left(\lambda A+\sum_i z_iL_i\right)
 \ \ge\ \frac{\lambda^n}{2n!}
      -4B_{n-1}|z|(1+\lambda+2|z|)^{n-1}.
\end{equation}
For $l=|z|/\lambda$ the error divided by $\lambda^n$ is at most $C_*(l+l^n)$ with $C_*=4^n B_{n-1}$, by bounding $1+\lambda+2|z|$ by $4\lambda\max(1,l)$.
In particular $C_*$ is known before choosing the jet length.

\subsection{A uniform mesh bound}

Choose an integer $B_*\ge1$ satisfying
\[
 C_*\left(\frac{n}{B_*}+\frac{n^n}{B_*^n}\right)<\frac1{4n!},
 \qquad \delta=B_*^{-2n}.
\]
For $m\ge1$ put
\[
                 N=nm+1,\qquad H_m=\sum_{j=1}^m 1/j,
                 \qquad M=dN/H_m.
\]
On the simplex $\Sigma=\{y_{ij}\ge0:\sum_{i,j}y_{ij}\le1\}$ in $nm$ coordinates take normalized volume and define
\[
       P_m(y)=\sum_{i=1}^n
          \left(M\sum_{j=1}^m y_{ij}/j-d\right)^{2n}.
\]
The slack coordinate $1-\sum y_{ij}$ makes $N$ barycentric coordinates.
The following bound is a finite version of the averaging step of \cite[Lemma~13.2]{V}.

\begin{lemma}[Moment and discretization]\label{lem:moment}
We have
\begin{equation}\label{eq:moment}
          \Expectation_{\Sigma}P_m
             \le n(2n)!(2n+1)(d/H_m)^{2n}.
\end{equation}
We can choose $m$ and then $T_0$ effectively so that for every prime $p$, with \eqref{eq:scale}, the uniform average of $P_m$ on the grid
\begin{equation}\label{eq:grid}
     y_{ij}=\frac{jp^j e_{ij}}{M\lambda},\qquad
     e_{ij}\in\Z_{\ge0},\qquad \sum_{i,j} jp^j e_{ij}\le t
\end{equation}
is strictly less than $\delta$.
\end{lemma}

\begin{proof}
Fix row $i$, set $c_\nu=1/j$ on its $j$-th entry and zero elsewhere, including the slack coordinate.
Put $b_\nu=c_\nu-H_m/N$.
Then $\sum b_\nu=0$, $|b_\nu|\le1$, and $\sum b_\nu^2\le\sum_{j\ge1}j^{-2}<2$.
The centered row in $P_m$ is $M\sum b_\nu y_\nu$.
For $r=2n$ the simplex integral gives
\[
 \Expectation_{\Sigma}\left(\sum_\nu b_\nu y_\nu\right)^r
 =\frac{r!}{N(N+1)\cdots(N+r-1)}
             [z^r]\prod_{\nu=1}^N(1-b_\nu z)^{-1}.
\]
Indeed the average of a monomial $y^\alpha$ of degree $r$ is
$(N-1)!\prod_\nu\alpha_\nu!/(N+r-1)!$ by iterated integration, cancelling the factorials in its multinomial coefficient.
The formal logarithm of the product has zero linear term, and each coefficient of degree $j\ge2$ has absolute value at most $2/j$.
Taking coefficientwise absolute bounds before exponentiation majorizes the product by
$\exp(\sum_{j\ge1}2z^j/j)=(1-z)^{-2}$.
Its coefficient of degree $r$ is $r+1$.
Multiplying by $M^r$, bounding the denominator below by $N^r$ and summing over rows proves \eqref{eq:moment}.

Increase $m$ until the right side is less than $\delta/2$, possible by divergence of the harmonic series.
With $m$ fixed, take $T_0$ a multiple of the denominator of $M$.
Each mesh width is at most $m/(MT_0)$, so their sum is at most
$\rho_0=nm^2/(MT_0)$.
Require $\rho_0\le1$.
The union $U$ of half-open grid boxes based at the points of \eqref{eq:grid}, extending in the positive directions, contains $\Sigma$ up to null sets and lies in $(1+\rho_0)\Sigma$.
On $2\Sigma$ the function $P_m$ and each of its first partial derivatives are bounded in absolute value by
\[
                 C_0=n(2M+d)^{2n},\qquad
                 C_1=2nM(2M+d)^{2n-1},
\]
respectively.
The grid average equals the average over $U$ of the values at the lower corners, since the boxes have equal volume.
The error in a box is at most $C_1\rho_0$.
Using $P_m\ge0$ and $\operatorname{vol}(U)\ge\operatorname{vol}(\Sigma)$, the grid average is at most
\[
               \Expectation_\Sigma P_m+
                    C_0\bigl((1+\rho_0)^{nm}-1\bigr)+C_1\rho_0 .
\]
Increase $T_0$ through the prescribed multiples until the last two terms sum to less than $\delta/2$.
This is a terminating rational computation uniform in $p$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:twist}]
On the reduced modification, refine the pullback of \eqref{eq:symbol} by the flag.
In local frames adapted to a flag the monomials of a symmetric power transform triangularly, in any characteristic.
Absolute Frobenius commutes with $\rho$ and its $j$-th iterate multiplies each line class by $p^j$.
Consequently the bundle
\[
                 \rho^*\JJ_t\otimes\OO\bigl(-\lambda(\rho^*H+E)\bigr)
\]
has a filtration by lines indexed once each by \eqref{eq:grid}.
By \eqref{eq:decomp} their classes are
\[
      Q_e=\lambda A+\sum_i z_i L_i,\qquad
      z_i=\sum_j p^j e_{ij}-d\lambda,\qquad
      z_i/\lambda=M\sum_j y_{ij}/j-d .
\]
By \Cref{lem:moment}, each $|z_i|/\lambda$ has grid $L^{2n}$ norm at most $1/B_*$.
Hence $l=\sum_i|z_i|/\lambda$ has mean at most $n/B_*$ and $n$-th moment at most $(n/B_*)^n$.
For large $p$, \eqref{eq:error} therefore gives average $c(Q_e)>\lambda^n/(4n!)$.
In a short exact sequence the middle value of $h^0-h^1$ is at least the sum of the end values by the long exact sequence.
This accounts for sections of quotients that do not lift.
There is a nonzero section of the filtered bundle.
Multiply by the defining section of $\lambda E$ and use $\rho_*\OO_{X'_p}=\OO_{X_p}$ by birationality and normality.
The projection formula gives \eqref{eq:jet}.
\end{proof}

\section{An explicit hypersurface degree}\label{sec:projection}

To use a section from \Cref{lem:twist} on the source of a marked map, we need a nonzero pullback.
A derivative can achieve this only if the cost of clearing its poles leaves a negative twist.
We bound the bases of jets where every derivative of sufficiently small weight vanishes.
The first part of the argument concerns scalar polynomials and uses weight, including weight one for the base slots.
Energy will control the degrees of the final symbols.

\subsection{Projection of high-index points}

For this subsection $s,b$ are positive integers, $P=p^{s-1}$, and $U$ is a tuple of $b$ Witt vectors of length $s$.
For a scalar polynomial $F$ in their slots define the index at $u$ as the least weight in the slots of the increment $Z$ occurring in $F(u+Z)$ under Witt addition.
Set $\ind_u0=\infty$.
Indices add on products, since the lowest weight parts multiply.
The invariant operator $F\mapsto[Z^\alpha]F(U+Z)$ lowers weighted degree by at least $\wt(\alpha)$ and index by at most $\wt(\alpha)$.
For degree, use joint homogeneity of addition.
For index, expand $F(u+(Z'+Z))$ and extract $Z^\alpha$.
Each surviving monomial in $Z'$ has weight at least $\ind_u F-\wt(\alpha)$.

For positive rationals $A,\theta$ define an integer $\cBB(s,b,A,\theta)$ by
\begin{align}
 \cBB(1,b,A,\theta)&=\max(1,\ceil{A}),\nonumber\\
 a_0&=A,\qquad a_{i+1}=(1+\floor{a_i})a_i\quad(0\le i<b),\nonumber\\
 h&=\ceil{2(b+1)/\theta},\qquad
 \cBB(s,b,A,\theta)=\cBB(s-1,b,h a_b,1)\quad(s>1).
 \label{eq:rec}
\end{align}
In the recursive call the $a_i$ and $h$ are recomputed from its arguments.

\begin{lemma}[Base slots, after {\cite[Lemma~3.4]{ABC}}]\label{lem:abc}
For all sufficiently large $p$ depending only on $s,b,A,\theta$ and any nonzero scalar polynomial $F$ over $k_p$ of weighted degree at most $AP$, there is a nonzero ordinary polynomial in the $b$ base slots of degree at most $\cBB(s,b,A,\theta)$ vanishing on the projections of all $u$ with $\ind_u F\ge\theta P$.
The same equation works over every field extension.
\end{lemma}

\begin{proof}
We track the several-variable constants in the proof of \cite[\S3.3]{ABC}.
For $s=1$ use $F$ itself, since positive index implies vanishing.
Assume $s\ge2$.

\paragraph{Removing one last slot.}
Let $Y$ be the last slot of one vector, let $d=\deg_Y F$, and let $\partial$ be the invariant derivative for a unit multi-index in its penultimate slot.
It is a derivation of weight $P/p$ and
\begin{equation}\label{eq:iterate}
                         \partial^p=\frac{\partial}{\partial Y} ,
\end{equation}
where the right side denotes ordinary differentiation in $Y$.
To see this, both sides are invariant derivations, the left by the Leibniz rule in characteristic $p$.
At the identity compute on the subgroup supported in the last two slots, the additive group of $W_2$.
In coordinates $x,Y$ there the derivation is
$\partial_x-x^{p-1}\partial_Y$ by the second Witt addition law.
Its $p$-th iterate takes $x$ to zero and $Y$ to $-(p-1)!=1$, and the other slots are fixed by the translations.
This proves \eqref{eq:iterate}.

Write $L$ for the rational function field in the other slots.
Triangularity gives $\partial L\subseteq L$ and $\partial Y\in L$.
For $d<p$ the list $F,\partial F,\ldots,\partial^d F$ is a basis of $L[Y]_{\le d}$.
In fact a first dependence would make the span up to the preceding term stable under $\partial$.
By \eqref{eq:iterate} it would contain the $d+1$ ordinary derivatives in $Y$ of orders zero through $d$, which have distinct degrees and nonzero leading coefficients.

Take the determinant of the coefficient matrix of this list in the monomials $1,Y,\ldots,Y^d$.
It is nonzero, independent of $Y$ and of weighted degree at most $(d+1)AP$.
Adding the $Y^j$-column times $Y^j$ to the constant column for every $j>0$ puts the full polynomials in that column.
Expansion there gives index at least $\ind_u F-dP/p$ at every $u$.
No nonzero minor at $u$ is needed.
Omitting $Y$ does not change the index of the determinant because truncation commutes with Witt addition.

\paragraph{Removing all last slots.}
At the $i$-th stage, starting from $i=0$, the current weighted degree is at most $a_iP$, so its degree in the next last slot is at most $\floor{a_i}$.
For
\[
              p>\max_{i<b} a_i,\qquad
              p>2\sum_{i<b}a_i/\theta ,
\]
the determinant procedure yields a nonzero polynomial on $b$ vectors of length $s-1$, of degree at most $a_bP$ and index at least $\theta P/2$ on the projected points.
Take its $h$-th power $H$, whose index is at least $(b+1)P$ there.

\paragraph{Shortening the scale.}
Now $U$ denotes the shortened vectors.
By perfection write
\[
                H(U)=\sum_{0\le I_j<p} U^I H_I(U)^p
\]
with one exponent for each remaining slot.
In the algebra over $k_p[U]$ obtained by imposing $Z_j^p=0$ on all ordinary increment variables, $H_I(U+Z)^p=H_I(U)^p$.
The translated monomials $(U+Z)^I$ are a basis over $k_p[U]$.
Indeed the ordinary differences $(U+Z)_j-U_j$ are a triangular change of variables with diagonal one, and both directions preserve the ideal of $p$-th powers because they fix zero.
The subsequent ordinary shifts by $U_j$ change the truncated basis by an invertible triangular matrix.

Compare the coefficients of $H(U+Z)$ in these two bases.
Each $H_I(U)^p$ is a polynomial combination of invariant derivatives of $H$ of weights at most
\[
                b(p-1)\sum_{j=0}^{s-2}p^j=b(P-1).
\]
Thus each has index at least $(b+1)P-b(P-1)\ge P$ at the projected points.
Choose any nonzero $H_I$.
Its index is at least $P/p$ and its weighted degree at most $ha_bP/p$, the latter also following from the distinct residue classes of the monomials modulo $p$.
Induction applies at length $s-1$ with the unchanged base slots, giving \eqref{eq:rec}.
Only finitely many lower thresholds for $p$ arise.
Finally the high-index condition is a finite list of coefficient vanishings, so the containment on $k_p$-points persists on extensions by the Nullstellensatz.
\end{proof}

\subsection{Projection coordinates and the cost of a derivative}

Return to the notation of \Cref{sec:twist}.
In characteristic zero choose a finite linear projection $h:X\to\PP^n$.
A general center misses $X$ and gives a finite map since $H=h^*\OO(1)$ is ample.
In case $X=\PP^n$ take the identity.
The map is surjective, generically \'etale and finite flat of degree $e=H^n$, the flatness following from miracle flatness \cite[Tag~\stacks{00R4}]{Stacks}.
Let $R$ be the divisor of $\det dh$, and $H_\infty=h^*(x_0=0)$.
Find a nonzero homogeneous form $G$ of degree $a\ge1$ on $\PP^n$ with
\begin{equation}\label{eq:poleform}
              B=h^*\Div(G)\ge H_\infty+R+D .
\end{equation}
The images of the indicated divisors are proper.
Take a form vanishing on their union and increase its power until the Cartier inequality holds.
Include the projection, its degree and \eqref{eq:poleform} in the finite data to be preserved.
In particular the reduction is \'etale over $G\ne0$.

Work now on a reduction with a lifted projection, suppressing $p$ in the notation for $X,D,H$.
Off $B$ a jet is given by its base and the positive slots $\xi$ of the $n$ affine coordinates of the projection.
Translate these $n$ Witt vectors by increments $Z$ in all slots.
This defines a formal translation upstairs by \'etaleness.
Transport the line of the translated section back by the level-zero projective transformation
$x_i\mapsto x_i+Z_{0,i}x_0$ for $i\ge1$, fixing $x_0$.
Let $D_\alpha\sigma$ be the coefficient of $Z^\alpha$ in the result.
In the frame $x_0^{-\lambda}$ it is simply coefficient extraction.
With $|\alpha_j|$ the total exponent at level $j$, put
\[
          w(\alpha)=\sum_{j=0}^m p^j|\alpha_j|,\qquad
          c(\alpha)=\sum_{j=0}^m (m+1-j)p^j|\alpha_j|.
\]

\begin{lemma}[Two pole estimates, {\cite[Lemma~14.3]{V}}]\label{lem:poles}
For $\sigma$ in \eqref{eq:jet}, the derivative $D_\alpha\sigma$ extends as a section of
\[
          \JJ_t\otimes\OO_X(-\lambda H+c(\alpha)R+w(\alpha)D).
\]
The coefficients of the polynomial $x_0^\lambda\sigma$ in $\xi$ have pole divisors bounded by $2t(R+D)$.
\end{lemma}

We include the local calculation in \applink{app:poles}.
The first estimate is proportional to the weight of the derivative.
Using a bound proportional only to $t$ there could consume the entire negative twist.
Choose a rational $\eta$ and define $\beta$ by
\begin{equation}\label{eq:eta}
       0<\eta<\min\{1,(2Ma(m+1))^{-1}\},\qquad
       \beta=\frac{1}{2M}.
\end{equation}
For $w(\alpha)<\eta t$, multiplication by $(h^*G)^{c(\alpha)}$ clears the poles and gives a section with twist $-\lambda'H$, where
\begin{equation}\label{eq:remaining}
         \lambda'=\lambda-a c(\alpha)
               \ge t/M-a(m+1)\eta t\ge\beta t .
\end{equation}

\subsection{The norm and the bad bases}

\begin{lemma}[Degree for one reduction]\label{lem:degree}
For every sufficiently large good reduction, and every $\sigma$ in \eqref{eq:jet}, there is a proper section of $X$ containing $\Supp B$ cut out in the given embedding by a form of degree at most
\begin{equation}\label{eq:cutdegree}
 \boxed{\displaystyle d_0=a+\cBB(m+1,n,e(2a+1)MT_0,\eta MT_0).}
\end{equation}
At every geometric log jet based outside this section, some $D_\alpha\sigma$ with $w(\alpha)<\eta t$ is nonzero.
\end{lemma}

\begin{proof}
We track the norm in \cite[Lemma~14.4]{V}.
Keep the slots $\xi$ indeterminate.
By \Cref{lem:poles},
\[
                  P(\xi)=(h^*G)^{2t}x_0^\lambda\sigma
\]
has coefficients in $H^0(X,h^*\OO(2at))$.
Its weight in $\xi$ is at most $t$, since weight on positive slots is bounded by energy.
In a local frame compute the determinant of multiplication by $P$ on $(h_*\OO_X)[\xi]$, locally free of rank $e$ over the polynomial ring on the base.
Changing the frame gives the $e$-th power of its transition, so the coefficients of the norm are sections of $\OO_{\PP^n}(2aet)$.
The weight in $\xi$ is at most $et$.
The generic determinant is nonzero since it is the field norm of a nonzero element after adjoining the indeterminates.
Dehomogenizing gives a nonzero scalar polynomial on $W_{m+1}^n$ with weighted degree at most
\[
                       2aet+et=e(2a+1)MT_0p^m .
\]

At a geometric jet over $G\ne0$ pull back the finite \'etale cover along the translated base to the formal power series ring in the increments.
Over the algebraically closed residue field the cover splits into $e$ sheets, by unique lifting successively through nilpotent thickenings.
The translated norm factors as the product of the resulting series.
On the chosen sheet the factor is the translated series for $\sigma$ in the indicated frame times the translated unit $G^{2t}$.
The other factors are regular.
Thus vanishing of all coefficients of weights $<\eta t$ on even one sheet gives index at least $\eta t$ for the norm at the projected jet.

Apply \Cref{lem:abc}.
Its degree and index scales are both $p^m$, so the two arguments must include the factor $T_0$ as in \eqref{eq:cutdegree}.
Homogenize the equation obtained, multiply by $G$ and pull back by the linear projection.
The result is a form of the asserted degree bound which is nonzero on $X$ by surjectivity.
Its zero set contains every bad base, including the removed boundary.
Here $d_0$ bounds the degree of the equation. The intersection divisor cut by a form of degree $j$ has degree $ej$ with respect to $H$.
\end{proof}

\section{From the cutoff to a log canonical inequality}\label{sec:transfer}

We finish \Cref{prop:cutoff}.
Fix $m,M,T_0$ from \Cref{lem:twist} and $e,a$ from \eqref{eq:poleform}.
The algorithm returns $d_0$ from \eqref{eq:cutdegree} and $\beta$ from \eqref{eq:eta}.
These numbers are final before a map $f$ or a prime is chosen.
We give the numerical argument of \cite[\S14.5]{V} to check that no additional uniform choices enter the output.

\subsection{A fixed class on a projective bundle}

First consider a complex fiber with all the indicated data, and a marked $f:(V,S)\to(X,D)$ satisfying the hypothesis on forms of degree at most $d_0$.
Put
\[
  L=f^*H,\quad T=\Omega^1_V(\log S),\quad J_V=K_V+S,\qquad
  \pi:Q=\PP_V(T^{\oplus m})\to V,\quad \zeta=c_1(\OO_Q(1)).
\]
The projective bundle parametrizes one-dimensional quotients.
The line bundle $L$ is nef and big by generic finiteness onto the image.

\begin{lemma}\label{lem:fixed}
The class $\zeta-\beta\pi^*L$ is pseudoeffective on $Q$.
\end{lemma}

\begin{proof}
We test the class against an arbitrary complete intersection of very ample divisors on a smooth projective modification of $Q$, as permitted by \cite[Theorems~2.2 and~2.4]{BDPP}.
Fix that modification and test for the duration of this proof.

\paragraph{Reduction of a single test.}
Spread the target data, $V,S,f$, the projective bundle and the test over a finitely generated subring of $\C$.
Include the components $D_i,S_j$ and equalities of effective Cartier divisors
\[
                       f^*D_i=\sum_j n_{ij}S_j .
\]
These exist because the generic image is outside $D$, the source is smooth and $S$ is a marking.
Retain the equations of line bundles, defining sections and unit identifications.
After localizing, retain smooth projective geometrically integral fibers, relative \snc\ boundaries, the finite data of \Cref{lem:twist,lem:degree}, and the isomorphism opens and intersection numbers of the test.
Also retain $L^{\dim V}>0$ and the condition on forms.
For the latter the failure is the projection, for one of the finitely many degrees, of the constructible condition that a form vanish on the source image but not on the target.
The projective space of forms includes coefficients over geometric extensions.
These spreadings only require an open of a model.
For example the specified Gr\"obner reductions, transverse charts and finite certificates persist after inverting finitely many elements, and the constructible images can be restricted by Chevalley's theorem \cite[Tag~\stacks{054K}]{Stacks}.

The model base may be taken smooth over an open of $\Spec\Z$ after shrinking.
Indeed its generic fiber over $\Q$ is generically smooth, and the smooth locus is open.
The image contains a nonempty open of $\Spec\Z$.
For a large enough prime $p$ choose a $k_p$-point there and lift it to $W_{m+1}(k_p)$ by smoothness, since the kernel of reduction is nilpotent.
This supplies simultaneous lifts of the data, in particular the boundary identities for \Cref{lem:symbol}.
Neither the localization nor the prime has to work for any other test.

\paragraph{A nonzero symbol.}
Apply \Cref{lem:twist,lem:degree} on the reduction.
The generic log jet of $V_p$ has base the generic point of $V_p$ since the log jet space is locally an affine space over that integral base.
Its image is based outside the bad section by the condition on forms.
Choose a derivative nonzero at the image jet.
After clearing its poles and pulling it back, \eqref{eq:remaining} gives a nonzero section on $V_p$ of energy at most $t$ with twist $-\lambda'L_p$, where $\lambda'\ge\beta t$.
The clearing factor is nonzero at the chosen jet.

Take the least filtration step containing the section.
Its symbol in the quotient \eqref{eq:symbol} is nonzero.
For each $j$ the natural map
\[
             \Sym^{u_j}((F^j)^*T_p)
                    \lhook\joinrel\longrightarrow \Sym^{p^ju_j}T_p
\]
sends monomials of a pulled-back frame to their $p^j$-th powers.
These are distinct basis monomials and the powered transition matrices make the map intrinsic.
If $q_j=p^ju_j$, then $\sum_j j q_j\le t$.
The tensor product of these images lies in the multidegree $(q_1,\ldots,q_m)$ summand of $\Sym^q(T_p^{\oplus m})$, where $q=\sum q_j$.
We have $q>0$ since a nonzero section of $-\lambda'L_p$ would contradict its negative intersection with $L_p^{\dim V-1}$, as $L_p$ is generated with positive top self-intersection.
Thus
\[
          q\zeta_p-\lambda'\pi_p^*L_p\ \text{is effective},\qquad
          0<q\le t,\quad \lambda'/q\ge\beta .
\]
Dividing by $q$ and adding a nonnegative multiple of the nef class $\pi_p^*L_p$ gives pseudoeffectivity of $\zeta_p-\beta\pi_p^*L_p$.

\paragraph{Returning to characteristic zero.}
The chosen intersection is therefore nonnegative on the reduction, since pulling back an effective divisor by a birational morphism preserves effectivity and the pulled-back nef class remains nef.
Its value in characteristic zero is the same.
The class being tested is independent of $p,q,\lambda'$ and of the test itself.
All tests are nonnegative, proving the lemma.
\end{proof}

\subsection{From cotangent slopes to the determinant}

\begin{lemma}\label{lem:det}
In the above setting, $J_V-\beta L$ is pseudoeffective.
\end{lemma}
\begin{proof}
Take $A$ ample on $V$ sufficiently positive that $\zeta+\pi^*A$ is ample on $Q$.
For every sufficiently small rational $\epsilon>0$ the class
\[
                    M_\epsilon=\frac{\beta L-\epsilon A}{1+\epsilon}
\]
is big, by openness of the big cone.
Adding $\epsilon(\zeta+\pi^*A)$ to the class of \Cref{lem:fixed} and dividing by $1+\epsilon$ makes $\zeta-\pi^*M_\epsilon$ big.
A nonzero section in a sufficiently divisible positive degree $l$ then induces
\[
 \OO_V(lM_\epsilon)\lhook\joinrel\longrightarrow
   \Sym^l(T^{\oplus m})\lhook\joinrel\longrightarrow (T^{\oplus m})^{\otimes l}.
\]
The second inclusion uses symmetrization in characteristic zero.
Projecting to a summand on which the map is nonzero gives an injection into $T^{\otimes l}$.
By Campana and P\u{a}un \cite[Theorem~4.1]{CPbig}, a big line in this tensor power implies that $J_V$ is big.

For a movable curve class $\alpha$ on $V$, meaning a numerical curve class pairing nonnegatively with every effective divisor, let $\mu_{\max,\alpha}(T)$ denote the supremum of $c_1(F)\cdot\alpha/\rk F$ over nonzero coherent subsheaves $F\subseteq T$.
The reflexive tensor powers in \cite[Theorem~4.2, (4.2.1)]{GKP} are ordinary tensor powers here because $T$ is locally free.
Additivity of maximal slopes applied to the injection gives
\[
                   l M_\epsilon\cdot\alpha
                       \le l\mu_{\max,\alpha}(T).
\]
To bound this last slope we may saturate $F$, since doing so adds an effective class to its first Chern class.
For a proper saturated subsheaf, the quotient $T/F$ is torsion free.
The quotient theorem of Campana and P\u{a}un \cite[Theorem~1.3, formula~(2)]{CPquot} applies because $J_V$ is pseudoeffective.
For a reduced \snc\ boundary the orbifold cotangent is the logarithmic cotangent and the identity cover suffices.
Thus $c_1(T/F)\cdot\alpha\ge0$.
It follows that $c_1(F)\cdot\alpha\le J_V\cdot\alpha$, also for $F=T$.
The right side is nonnegative, so division by $\rk F\ge1$ preserves this upper bound.
Letting $\epsilon$ tend to zero gives
\[
               \beta L\cdot\alpha
                  \le\mu_{\max,\alpha}(T)\le J_V\cdot\alpha .
\]
Movable curve duality \cite[Theorems~2.2 and~2.4]{BDPP} proves the assertion.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{prop:cutoff}]
The preceding lemmas prove the estimate over $\C$.
For any characteristic-zero geometric fiber and map, descend the finite data to the algebraic closure of a finitely generated field and embed that closure into $\C$.
The condition on forms is unchanged by extension, since it is equality of kernels of two restriction maps on a finite-dimensional space in each of finitely many degrees.
Pseudoeffectivity is unchanged by the criterion in \Cref{sec:exact}.

For an integral parameter base first prepare the data on the geometric generic fiber.
Spread the flag, \eqref{eq:decomp}, all embeddings and the tree of cuts with its free resolutions, the finite projection of fixed degree and \eqref{eq:poleform} as explained in \Cref{sec:finite}.
The tests include smoothness and geometric integrality where required, the boundary presentation, the inverse over a dense open for the modification, the bundle identifications, exactness of the complexes, properness of the cuts and the nonvanishing of the Jacobian determinant generically on each target.
Thus one obtains the required computable parameter open and, if needed, a finite cover.
The constants $B_0,d,n,e,a$ used in the choices work throughout it.
All remaining choices are rational calculations with these constants.
For each individual characteristic-zero fiber, one can now spread again over a finitely generated $\Z$-algebra in the proof of \Cref{lem:fixed}.
The primes lost in this second spreading may depend on the fiber, the map and the intersection test.
No such prime occurs in \eqref{eq:cutdegree} or \eqref{eq:eta}.
This proves both parts of the cutoff proposition.
\end{proof}

\section{Specializing a finite computation}\label{sec:families}

For a family of pairs it is tempting to run the algorithm on the geometric generic fiber and close up its answer.
This could miss new subvarieties in special fibers.
We retain the finite algebraic data proving the answer, including the families of possible images.
We verify these data on an open, then repeat on its complement.

\begin{example}[Colliding marked points]\label{ex:collision}
On $\PP^1$ mark $0,1,\infty$ and a moving point $u\in\PP^1$.
Away from the three collisions the log canonical degree is two, and it drops to one at a collision.
Every fiber is of log general type and its exceptional set is exactly the support of the markings.
Indeed, the only positive-dimensional subvariety is the whole line.
For the polarization $\OO(1)$ the coefficient one works on the entire base by the ramification formula, since the reduced inverse image together with the ramification divisor dominates the pullback of the reduced boundary.
If instead we mark just $0,\infty,u$, the exceptional set jumps to the entire line at either collision.
Thus even a smooth constant family of ambient varieties calls for keeping track of the boundary on each stratum.
\end{example}

\familytheorem*

\begin{proof}
Replace the base by its reduction and find the indicated locus by \Cref{lem:finite}, testing scheme-theoretic integrality of ambient fibers and properness of the boundary support.
Split into locally closed pieces of constant fiber dimension and use affine charts with a fixed relative embedding.
It suffices by induction on dimension to work over a nonempty open of one integral piece $B$.
When splitting a reducible closed set take disjoint dense opens of its components first and treat their lower-dimensional remainder separately.

\paragraph{The generic computation.}
Over $\overline{K(B)}$ run the proof of \Cref{thm:main}.
Its computation is finite.
All equations describing the resulting objects, including the auxiliary parameter spaces, have coefficients in a single finite extension of $K(B)$.
For example, a primitive element over the function field of a space of sections is retained by its equation on that space, with the indicated domain of definition.
It need not be algebraic over $K(B)$.
Only the coefficients defining this \emph{presentation} and its domains are put in the outer finite extension.
Spread the list to an integral finite cover $\widetilde B$ of a dense open in $B$, as in \Cref{sec:finite}.

\paragraph{What is checked.}
The following conditions suffice for the specialized list to prove the same assertions.
They refer only to algebraic objects already in the list.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item At each node in \Cref{sec:exact} keep its integral subvariety with the recorded dimension, the boundary test, the resolution when needed and the full inverse image of its isomorphism open.
Keep the equality of supports defining the reduced boundary, the \snc\ data and the witnesses for the polarizations.
For \Cref{prop:adjoint} retain either the negative intersection with the same number or \eqref{eq:comparison} with the same image dimension and exceptional support bound.
For a positive-dimensional node with big adjoint keep the dense open \eqref{eq:open}, with the image checked by projection, and require its closed complement to be the union of the children.
Check that the output is precisely the union of the positive-dimensional leaves recorded for failure of bigness and the boundary.
All inclusions and equalities of closed sets here are on supports.

\item At every call of \Cref{lem:containers} retain the auxiliary spaces and maps relating their points.
Check that the base pieces cover, that the original family on omitted parameters is passed to the designated child, and that every remaining parameter has a lift to the good cover.
For every lift require the indicated integral families to cover the old fiber.
Require the zero-dimensional stops to have fiber dimension at most zero.
For a branch set aside in a proper closed subset of the target require properness and containment of the projected image.
On every auxiliary fiber check the resolution, the dense isomorphism open and the child for its complement.
Retain $e=\operatorname{pr}_X\pi$, the equality $\Delta_u=(e_u^{-1}D)_{\red}$, the \snc\ presentation and the generating sections for $A_u-e_u^*H$.
Require the full spaces of forms for every $1\le j\le d_0$ before imposing the nonvanishing restriction.
In \eqref{eq:incidence} check the parameter condition and the fiberwise image equality on points, for all forms of each listed degree.
The returned closed subsets must be proper in their integral targets and their unions and the minima of coefficients as specified.

\item For each invocation of \Cref{prop:cutoff} require its finite data on the entire indicated auxiliary space.
If a further finite cover supplies them, check that every parameter has a good lift.
These include a flag on a modification, a divisor decomposition witnessing bigness, the restrictions and resolutions bounding cohomology, and the projection with its divisor inequality.
The fixed integers and rational comparisons can then be used unchanged.
The marked maps, primes and complete-intersection tests used to prove \eqref{eq:cutoff} are not in the list.
\end{enumerate}

These tests suffice by induction up the finite tree.
For instance, the proof of \Cref{lem:containers} uses dominance to \emph{obtain} the cutoff data.
With the data in (3), every fiber to which the cutoff is applied already has the required witnesses.
Every image either satisfies its estimate there or is treated by a specified child.
Thus (2) proves the assertions about all marked maps even on fibers where the original dominance relations change.
With those assertions, (1) gives both inclusions of the exactness proof, also for subvarieties defined only over a field extension of a special fiber.
The unit of induction is a node of the stored tree.
We need neither rerun the generic choices nor prove stabilization of a new collection of counterexamples.

\paragraph{Computing the open.}
For each requirement take the space of its possible failures, including all auxiliary parameters on the path to that node.
For example a failure of the incidence equality is witnessed by a parameter, a form and a point satisfying one of the two membership conditions and failing the other.
Absence of a lift is a quantified condition on the lower parameter space.
Each failure set is constructible by \Cref{lem:finite}.
Its projection to $\widetilde B$ misses the geometric generic point by the construction over $\overline{K(B)}$, where the tests were made on whole parameter spaces.
Delete the closures of the projected failures, then their finite images on $B$.
This yields a computable nonempty open $B^0$.
The same argument covers nested auxiliary spaces that are open subsets of projective spaces and have no proper map to $B$.
In particular we never use a commutation rule for closure and specialization.

\paragraph{Descent and the remainder.}
On the restricted cover the output is a closed subset of the pulled-back $\mathcal X$.
Take its reduced image under the finite map to $\mathcal X_{B^0}$.
Over an algebraically closed geometric point of $B^0$ there is a lift, and every lift gives the same intrinsic answer.
Thus taking the finite image gives precisely the required support on each fiber.
The log Kodaira dimension is certified by the root test, and the rational coefficient is common to the lifts.
If several lists are used take the minimum of their positive coefficients.
The closed remainder has smaller dimension.
Induction terminates and gives the desired partition.
\end{proof}

\begin{proof}[Proof of \Cref{cor:uniform}]
Take the finite disjoint union of coefficient spaces over $\Q$ for the possible degree lists, allowing identically zero forms.
Use the universal pair and its fixed embedding.
To allow equations defining $X$ only set-theoretically, first restrict to the constructible locus of nonempty geometrically irreducible support with proper boundary, using \Cref{lem:finite}.
On each integral base piece take the saturated radical of the ideal in the generic fiber over the function field.
That field is perfect, so the resulting generic scheme is geometrically reduced and hence geometrically integral.
Spread its equations to a dense open.
Verify geometric integrality and equality of supports with the original equations on every fiber of a smaller computable open by \Cref{lem:finite}.
Restrict the old boundary to this new family and repeat on the lower-dimensional remainder.
This produces finitely many families with geometrically integral fibers, preserving all the original supports and their hyperplane classes.
It avoids any assumption that formation of the radical commutes with specialization.
Apply \Cref{thm:family} and take the maximum of the hypersurface product bounds of \Cref{lem:finite} for the output equations, including the ambient equations, over all charts of all strata.
Only degrees in the projective variables enter. For an empty locus use zero as the degree bound.
Take the minimum of the finitely many coefficients on log general type strata, using one if there are none.
Every presentation in the stated bounds gives a geometric point after field extension.
Both conclusions follow.
\end{proof}

\section{Specialization with a prescribed point}\label{sec:special}

We now pass from strata to the total space. Throughout \Cref{sec:special,sec:relative,sec:effective} the morphism $\pi\colon\XX\to B$ is projective in characteristic zero and the boundary is empty. A \emph{witness} for a point is a positive-dimensional integral subvariety through it that fails to be of general type. The result below concerns the position of a limit point. It uses no effective degree bound.

 Say that a constructible set $F\subseteq|\XX|$ is \emph{exceptional} if for every geometric fiber $T$ over every $\Omega$ each $\Omega$-point of $T$ mapping into $F$ belongs to $E(T)$. Constructible sets here and below carry their usual interpretation after extension of scalars, by inverse image on underlying spaces.

\begin{proposition}\label{prop:closure}
The closure in $\XX$ of an exceptional constructible set is exceptional.
\end{proposition}

There is a useful distinction between this assertion and specialization in the base. If a fiber contains a subvariety that is not of general type, a proof that the limit fiber contains \emph{some} such subvariety would still leave the position of the limiting point undetermined.

\subsection{Components of a degeneration}

For a projective integral variety $W$ write $P_m(W)=h^0(\widetilde W,mK_{\widetilde W})$, using a smooth projective model. We use resolution in characteristic zero~\cite[Theorem~1.1.6 with empty boundary]{Tem}. The plurigenera are birational invariants. Indeed, on a smooth common resolution, a birational morphism between smooth varieties pulls back regular pluricanonical forms, and forms upstairs descend across codimension at least two by regularity on the target. They also commute with field extension on a fixed smooth model by flat base change, as in \Cref{sec:exact}.

\begin{lemma}[Every component]\label{lem:tak}
Let $Z\to A$ be a dominant projective morphism from an integral variety to a smooth integral complex curve. Suppose that its geometric generic fiber is integral of dimension $s>0$ and is not of general type. For every closed $a\in A$, each component of $(Z_a)_{\red}$ has dimension $s$ and is not of general type.
\end{lemma}
\begin{proof}
A uniformizer at $a$ cuts out a nonzero effective Cartier divisor locally along the fiber. The principal ideal theorem and the dimension formula give the dimension assertion. Take a projective resolution $r\colon R\to Z$. The geometric generic fiber of $R\to A$ is smooth by generic smoothness and is a projective model of the given generic fiber. In fact, the generic fiber is integral by localization and is birational to a geometrically integral variety, hence is geometrically integral in characteristic zero. Stein factorization~\cite[Tag \stacks{03GX}]{Stacks} gives connected fibers since the finite part is birational over the normal curve $A$.

Write $V_i$ for the components of $(R_a)_{\red}$. Takayama's lower semicontinuity theorem, in the form given in his survey~\cite[Theorem~1.5(2)]{Tak}, applies to the germ at $a$ of this projective morphism with smooth total space. It gives, for each $m\ge1$,
\begin{equation}\label{eq:tak}
       \sum_i P_m(V_i)\ \le\ P_m(R_t)=P_m(R_{\bar\eta}),
\end{equation}
where $t$ is general and $\bar\eta$ is a geometric generic point of $A$. For the equality, restrict to the smooth locus on the base and use cohomology and base change for the $m$th power of the relative canonical bundle. We may choose $t$ separately for each $m$. The left side uses smooth models of the reduced components, even for a multiple fiber.

Given a component $W$ of $(Z_a)_{\red}$, proper surjectivity and irreducibility give an $i$ with $r(V_i)=W$. Both have dimension $s$. If $W$ were of general type, so would be $V_i$. Indeed, after resolution of the generically finite rational map between smooth models, its differential has nonzero determinant in characteristic zero. Pullbacks of pluricanonical sections on the target therefore inject into those on the source. The term $P_m(V_i)$ would grow at least as a positive multiple of $m^s$ along sufficiently divisible $m$, contradicting \eqref{eq:tak}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\fill[DarkBlue!4] (0,0) rectangle (3.2,2.25);
\draw[DarkBlue,thick] (1.6,1.1) ellipse (1.18 and .77);
\fill[DarkRed] (2.78,1.1) circle (2.4pt);
\node[DarkRed,anchor=south east] at (2.72,1.09) {$x_{\bar\eta}$};
\node at (1.6,-.28) {Geometric generic witness};
\draw[->,thick] (3.48,1.1) -- node[above,align=center]{finite base change\\and closure} (6.72,1.1);
\fill[DarkBlue!4] (7,0) rectangle (10.9,2.25);
\draw[DarkBlue!60,thick] (8.15,1.1) ellipse (.84 and .8);
\draw[DarkBlue,very thick] (9.73,1.1) ellipse (.9 and .63);
\fill[DarkRed] (10.63,1.1) circle (2.4pt);
\node[DarkRed,anchor=south east] at (10.58,1.09) {$x_a$};
\node at (8.15,1.08) {$W_1$};
\node at (9.65,1.08) {$W_2$};
\node at (8.95,-.28) {Reduced special fiber};
\end{tikzpicture}
\caption{The marked point can specialize to just one component, here $W_2$. A bound for $W_1$ alone would give no information there. Inequality~\eqref{eq:tak} controls a component above each $W_i$.}
\label{fig:point}
\end{figure}

\subsection{Following the section}

We recall a curve selection argument. In an integral complex variety, given a closed point $x$ outside a dense open $U$, there is an integral curve through $x$ meeting $U$. Work in an affine neighborhood of dimension $n$ and use a finite Noether normalization to $\mathbb A^n$. Take a line through the image of $x$ not contained in the closed image of the complement of $U$. Its preimage is cut out by $n-1$ equations. A component through $x$ has dimension at least one by the height theorem and at most one by finiteness. It maps onto the line. Normalizing that component gives a smooth curve with a point over $x$.

\begin{proof}[Proof of \Cref{prop:closure}]
First work over $\C$ and fix a closed point $x$ of $\overline F$. We may assume $x\notin F$. On an irreducible component of $\overline F$ through $x$, constructibility gives a dense open contained in $F$. Curve selection gives a morphism $v\colon A\to\XX$ from a smooth integral curve with $v(a)=x$ and generic point in $F$. Use $\pi v$ to pull the family back to $A$, so $v$ becomes a section.

Over $\overline{\C(A)}$ choose a positive-dimensional integral witness $Y$ for the section point in \eqref{eq:E}. Its equations descend to a finite extension of $\C(A)$. Normalize $A$ in this extension and take any point above $a$. Retain the notation $A,a,v$ after this change. In the new family take the reduced closure $Z$ of the descended generic witness. This closure is integral, projective over $A$, and has geometric generic fiber $Y$. The inverse image of $Z$ under the section is closed and contains the generic point, so $v(a)\in Z_a$. By \Cref{lem:tak} every component through this point is a witness in the original complex fiber. The residue field at the chosen lift is still $\C$.

For the field issue, fix arbitrary data and a geometric point of $\overline F$. Descend the finite equations for the family and $F$ to a finitely generated field $k$ over $\Q$. Closures of constructible sets commute with extension of the ground field. On affine pieces one writes the set as a finite union of $V(I)\cap D(h)$ and uses flat base change for $I:h^\infty$. The exceptional property descends to $k$ in the following sense. Given a point of $F$ over an algebraically closed extension of $k$, put that extension and the original ground field into a common algebraically closed overfield. There is a witness over this larger field. The descent of an individual witness through a specified point is justified in \Cref{lem:witness} below. Thus we can use the complex argument after an embedding $k\hookrightarrow\C$.

Enlarge $k$ by the finitely many coordinates of the chosen geometric point of $\overline F$, then embed the enlarged field into $\C$. The point becomes a complex point. The witness just obtained over $\C$ descends by \Cref{lem:witness} to the algebraic closure of the enlarged field and hence exists over the original algebraically closed field of the point.
\end{proof}

\begin{lemma}[Field extensions and models]\label{lem:witness}
Let $T$ be projective over an algebraically closed field $k$ of characteristic zero. If $x\in T(k)$ acquires a witness in \eqref{eq:E} after an algebraically closed field extension, it already has one over the original field. Moreover, on a smooth projective family with geometrically integral fibers over a smooth integral base in characteristic zero, each $P_m$ is constant on geometric fibers.
\end{lemma}
\begin{proof}
For constancy, zero-dimensional fibers give $P_m=1$. In positive dimension fix $m$ and first work over $\C$. Upper semicontinuity gives the minimum, equal to the geometric generic value, on a dense open. At any closed point of its complement take a normalized curve meeting that open. The pullback family is smooth with integral fibers. Apply \eqref{eq:tak} to obtain the opposite inequality at the given point. The inequality itself makes no assumption on the Kodaira dimension of the generic fiber. All jump loci are closed, so there is no jump even at nonclosed points. The same conclusion in characteristic zero follows by descending a finite presentation to a finitely generated field, then embedding it into $\C$. One can take the original base geometrically integral by first working on geometric components. Indeed, smooth components are disjoint and components of a smooth integral base after algebraic closure are conjugate. The smoothness and geometric fiber conditions descend by faithful field extension, and section dimensions on fibers are unchanged. This argument works separately for every $m$.

For descent of a witness, spread out its equations, the specified point inclusion and a projective resolution with a birational isomorphism on dense opens over an integral finitely generated algebra over the original field. After shrinking, the base is smooth, the witness fibers are geometrically integral of the original dimension, and the resolving family is smooth projective with geometrically integral fibers and fiberwise birational to them. These conditions hold on an open by generic flatness, openness near a geometrically integral generic fiber~\cite[Tags \stacks{0559} and \stacks{0578}]{Stacks}, and spreading out the isomorphism and its inverse. Constancy just proved shows that the model over every closed point still fails to be of general type. Such a closed point has residue field equal to the original field. Extension in the other direction follows by base change of a model.
\end{proof}

Only the complex inequality in \Cref{lem:tak} was used to prove \Cref{lem:witness}. In particular the descent argument does not require relative closedness.

\subsection{Finite families of components}

We record the geometric operation behind both the countable and finite constructions. Its algorithmic form is given in \applink{app:operations}.

\begin{lemma}\label{lem:split}
After a finite locally closed stratification of $B$ and finite surjective covers of the strata, the reduced supports of the geometric fibers of a projective family can be presented as finite unions of geometrically integral projective fibers of fixed dimensions. The presenting families admit fiberwise smooth projective models on each stratum, with a specified dense isomorphism open on each fiber. The general-type status of each presenting family can be taken constant.
\end{lemma}
\begin{proof}
Discard nilpotents and separate irreducible base pieces. Over an integral piece take the geometric components of the reduced generic fiber. All are defined over one finite extension of the function field. After shrinking we have a finite surjective integral cover realizing the extension, which we can take smooth over the ground field by further shrinking. Spread out the component equations and their resolutions as in \Cref{lem:witness}. Equality of supports in all remaining fibers follows by deleting the constructible image of the symmetric difference and its closure, which misses the generic point. The empty list works for an empty generic fiber. A discarded closed subset on a finite integral cover has proper closed image on the base if it misses the generic point. On the remaining base complement repeat with the original family, reducing the base dimension. Constancy of the plurigenera gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:countable}
Independently of \GLang, the exceptional points are given by a countable union of closed subsets of the total space, simultaneously on all geometric fibers.
\end{corollary}
\begin{proof}
Work locally on finitely many affine charts of the base with relative projective embeddings. For each finite list of degrees, take all tuples of homogeneous equations of those degrees, allowing arbitrary coefficients, and intersect the fibers with the resulting zero sets. Apply \Cref{lem:split} over this coefficient space times the base. Keep all positive-dimensional presenting fibers that are not of general type. Their images in $\XX$ are constructible by Chevalley's theorem~\cite[Tag \stacks{054H}]{Stacks}. The image condition on geometric points is exact, since a nonempty finite type fiber over an algebraically closed field has a rational point there. Each such image is exceptional and so is its closure by \Cref{prop:closure}. Every witness has a finite list of defining equations and is therefore represented. Taking all lists proves the assertion.
\end{proof}

\section{From absolute nondensity to a relative closed set}\label{sec:relative}

We now prove the equivalence in the introduction. The forward implication needs an absolute statement only on smooth projective varieties. The price of using it is that the auxiliary variety may have the dimension of the total space. We first describe the reduction and then construct the requisite closed subset.

\relativeclosed*

\begin{proposition}[A proper containing set]\label{prop:bound}
Assume \GLang. Let $X\subseteq\PP^N_U$ have geometrically integral fibers of dimension $s>0$ over a smooth integral base $U$, with geometric generic fiber of general type. After shrinking $U$ to a nonempty open, there is a closed $P\subseteq X$ such that for every geometric fiber $T$,
\[
                   E(T)\subseteq P_T,\qquad \dim P_T<s ,
\]
where $P_T$ denotes the restriction of $P$ to $T$.
\end{proposition}

\begin{proof}[Forward implication of \Cref{thm:closed} given \Cref{prop:bound}]
We may descend the finite presentation to a finitely generated field over $\Q$ and use finitely many affine charts of the base. We construct a constructible set $F$ realizing \eqref{eq:relative} over all algebraically closed extensions. Its inverse image then works for the original ground field.

Order the recursive calls lexicographically by
\[
            \bigl(\max_{\bar b}\dim \XX_{\bar b},\ \dim B\bigr).
\]
Empty families and families of fiber dimension at most zero return the empty set. Separate the base into integral pieces. On a dense open of each, use the cover and component presentation of \Cref{lem:split}. Work separately on each presenting family. A point component contributes nothing. A positive-dimensional component that is not of general type contributes its whole support. For a component of general type apply \Cref{prop:bound}, shrinking again. On this open, every witness in $T$ lies in $P_T$ and every witness there qualifies in $T$. Consequently
\begin{equation}\label{eq:recursion}
                      E(T)=E((P_T)_{\red}).
\end{equation}
Recurse on $P$ over the cover. The first coordinate decreases. Before descending, delete from the original stratum the finite images of all the discarded closed subsets on the cover, so every remaining lift works for all presenting families. On the discarded part of the original base recurse on the original family. The first coordinate cannot increase and the second decreases. Each step has finite branching, so this is a finite construction.

Take unions and constructible images back down to $\XX$. A geometric point of the base lifts to the finite cover over its own algebraically closed field. At any such lift the component families cover the fiber, and an integral witness lies in one member of this finite union. Hence the projected answer is exact. By \Cref{prop:closure} taking its closure adds no points on any geometric fiber. In particular the closure has the same underlying set, as can be tested after extending residue fields to algebraic closures.

Endow this closed set with its reduced structure. All geometric points determine a closed support uniquely. For an arbitrary base change the same fiber equality holds after reduction, since the points over algebraically closed fields are unchanged by reduction. This gives the asserted compatibility even for a base change outside the finite type category. Finally $\pi$ is closed, so the complement of $\pi(\EE)$ has the stated description.
\end{proof}

\begin{example}[Reduction after base change]\label{ex:reduction}
Take $\XX=\PP^1\times\mathbb A^1_s$ over $\mathbb A^1_t$ via $t=s^2$. Each reduced geometric fiber is a union of projective lines. The answer is all of $\XX$, yet its fiber at zero is a double line in the sense that it is $\PP^1$ over the dual numbers. Pulling back by $t=0$ and then reducing gives exactly $\PP^1$. For a different phenomenon, take the disjoint union of a constant smooth curve of genus two over the base and a projective line lying only over zero. Its generic exceptional set is empty and its relative exceptional locus is the entire extra line.
\end{example}

\subsection{A double cover with big canonical bundle}

The next lemma is the double-cover step of Abramovich and Voloch~\cite[\S3.1]{AV} with the twist chosen on the total space. It avoids any need for a quantitative fiber space theorem.

\begin{lemma}\label{lem:double}
Let $f\colon Y\to B_0$ be dominant between smooth projective integral varieties over an algebraically closed field of characteristic zero, with geometrically integral generic fiber of general type. If $\dim B_0>0$, there is a finite flat double cover $B_1\to B_0$ for which $M$ is smooth, integral and of general type, where
\[
              q\colon M=Y\times_{B_0}B_1\longrightarrow Y .
\]
\end{lemma}
\begin{proof}
Choose very ample divisors $A$ on $Y$ and $L$ on $B_0$. Over the generic point $\eta$, $K_Y$ restricts to $K_{Y_\eta}$ up to a constant line. Bigness gives a nonzero section of $mK_Y-A$ on the generic fiber for some $m\ge1$. For a point fiber this is automatic. Otherwise, for $t=\dim Y_\eta$, $h^0(Y_\eta,mK_{Y_\eta})$ grows at least as a positive multiple of $m^t$ along divisible $m$. The image under restriction to a general divisor in $|A_\eta|$ has dimension $O(m^{t-1})$, by bounding the restricted line bundle above by a fixed ample bundle raised to the $m$th power. A section exists over the function field by flat base change. The coherent sheaf $f_*\OO_Y(mK_Y-A)$ thus has positive rank. Twisting by a sufficiently large multiple of $L$ makes it globally generated. The projection formula gives, for some $r\ge0$,
\[
                     mK_Y+r f^*L\ \sim\ A+G,\qquad G\ge0.
\]
Choose $l$ large with $ml\ge r$. Then $K_Y+l f^*L$ is big.

A general divisor $H\in |2lL|$ is smooth, and $f^*H$ is smooth by Bertini applied to the base-point-free subsystem on $Y$. Both are nonempty since $f$ is surjective and the base has positive dimension. Form the double cover using $\OO_{B_0}\oplus\OO_{B_0}(-lL)$ with multiplication defined by the section of $2lL$. Its pullback has local equation $z^2=h$ for a local equation $h$ of $f^*H$. Smoothness follows from the Jacobian criterion. Valuation one along a branch component precludes a square in the function field in any rational trivialization. Finite flatness then gives integrality. By adjunction in the total space of $\OO_Y(l f^*L)$,
\[
                            K_M=q^*(K_Y+l f^*L).
\]
A finite surjective pullback of a big divisor is big, proving the lemma.
\end{proof}

\begin{proof}[Proof of \Cref{prop:bound}]
The construction may be made over the algebraic closure of a finitely generated field of definition, using finite algebraic extensions for all individual choices. Here are the details of this reduction. We may present the family and the conditions of the proposition over a finitely generated subfield. The geometric generic type is preserved by extending its function field and passing to smooth models. For a geometrically integral piece, finite extensions of constants may be removed by taking the finite image of the resulting closed set after shrinking. A finite union of proper closed subsets of an integral geometric fiber is proper. If necessary first split the finitely many geometric base components over that closure, working on disjoint dense opens. It thus suffices to give the construction over an algebraically closed field $k$ of finite transcendence degree over $\Q$.

Shrink to a smooth affine base open. Keep the reduced closure of the generic fiber, shrinking to remove any other components of the total space. Take a smooth projective compactification $B_0$ of the base, after shrinking if necessary, and resolve the closure of the family in $\PP^N\times B_0$. Write $Y$ for the resulting smooth projective variety, $f\colon Y\to B_0$ for its projection, and
\[
                         r\colon Y_U\longrightarrow X
\]
for the projective birational morphism on the base open. Its isomorphism locus contains an open $O\subseteq X$ dense on each fiber after shrinking. The geometric generic fiber of $Y$ is a smooth projective model of that of $X$. Use \Cref{lem:double} to form $M$, taking $M=Y$ and $q$ the identity if the base is a point.

We need a proper closed $P_M\subset M$ containing the witnesses over \emph{all} algebraically closed extensions of $k$. Embed $k$ into $\C$ and take the closure of $E(M_\C)$, proper by \GLang. This closure is invariant under $\operatorname{Aut}(\C/k)$, since resolutions and bigness are preserved by conjugation. It descends to $k$. Indeed, in a projective embedding the reduced row echelon basis of each graded piece of the ideal is fixed by every such automorphism. The fixed field is $k$, since any element transcendental over $k$ can be moved by changing a transcendence basis and extending to the algebraic closure. Finitely many degrees generate the ideal. If a witness over an extension escaped this descended set, its equations, a model, and a point outside the set would be defined over a finitely generated extension of $k$. This field embeds in $\C$ over $k$, contradicting the definition of the closure.

Now take
\begin{equation}\label{eq:containing}
                 P=(X\setminus O)\ \cup\ r\bigl(q(P_M)|_U\bigr).
\end{equation}
Both terms are closed and proper in the total space. For the second, $q$ is finite and $r$ birational and proper. After shrinking $U$, the fiber dimension of their union is less than $s$ by upper semicontinuity. Let $W\subseteq T$ be a witness meeting $O$. Its strict transform in the corresponding fiber of $Y$ is birational to $W$. Choose a geometric lift of the base point to $B_1$. The fiber of $M$ over this lift is the original fiber of $Y$ over the same algebraically closed field, even over the branch divisor. Hence over the field $\Omega$ of the point the strict transform is a witness in $M_\Omega$ and lies in $(P_M)_\Omega$. Its proper image is $W$. This proves the required containment.
\end{proof}

\subsection{Why the absolute hypothesis is necessary}

\begin{proof}[Reverse implication of \Cref{thm:closed}]
Let $M$ be a smooth projective integral complex variety of general type of dimension $n>0$. If $E(M)$ is dense, the proposed closed subset for $M\to\Spec\C$ must be all of $M$. Use \eqref{eq:relative} with $\Omega=\overline{\C(M)}$ and the point given by the generic point of $M$. We obtain an integral witness of dimension $s>0$ through that point. Together with a resolution and its map to the witness, it descends to a finite extension of $\C(M)$. Take a smooth integral model $D$ of this field and spread out a resolution of the witness. After shrinking we obtain a smooth projective family $p\colon Z\to D$ with integral fibers and a dominant evaluation $e\colon Z\to M$. For the generic fiber $F$ of $p$, the induced map $e_\eta\colon F\to M_{\C(D)}$ is generically finite onto its image. The image of $e$ contains the generic point of $M$ because the chosen witness contains that point after extension and the resolution surjects onto the witness. The smooth generic fiber $F$ is not of general type.

Here is the differential argument for a covering family, as in~\cite[\S14.6]{V}. At the generic point of $Z$, pullbacks from $M$ span an $n$-dimensional subspace of $\Omega^1_Z$ by separability. They surject onto the relative cotangent space of dimension $s$ by generic finiteness of $e_\eta$ onto its image and separability. Complete them to a basis by $\dim D+s-n$ differentials from $D$, regular after shrinking $D$. Wedging with these forms gives a generically nonzero map $e^*K_M\to K_Z$. Restriction to $F$ gives a nonzero map to $K_F$ up to a constant line. Write a positive multiple of $K_M$ as an ample divisor plus an effective divisor. The ample part pulls back to a big divisor on $F$ by generic finiteness, and the effective part restricts effectively by dominance of $e$. Thus $K_F$ is big, a contradiction. For $n=0$ the assertion is immediate.
\end{proof}

\section{Computing the relative exceptional locus}\label{sec:effective}

The two recursions in \Cref{sec:incidence,sec:relative} lead to different ways of computing the same closed subset. We first give the direct construction using the strata of \Cref{thm:family}. We then show that even an algorithm producing a possibly larger closed subset on a \emph{single smooth variety} suffices. For smooth surfaces of general type one can bypass both recursions.

\subsection{The numerical estimate and the decision problem}\label{sec:inputs}

Use the field presentation and the finite operations of \Cref{sec:finite}. Work on finitely many affine charts of $B$ with relative embeddings inducing $H$. Sections are given by regular formulas or by their graphs with the specified identifications. For a reduced closed set we return radical ideals on affine charts or saturated radical ideals in projective coordinates. For nonreduced schemes take the inverse images of these ideals under the quotient by the nilradical.

We distinguish two inputs.

\begin{description}[style=nextline,leftmargin=1.9em,labelindent=0pt]
\item[\Num\quad Absolute numerical estimate.]
For every smooth geometrically integral projective variety $M/K$ of general type of positive dimension with very ample bundle $A$, there are a proper closed subset $P_M$ and a rational $\beta>0$, allowing a finite field extension for their definition. Over every algebraically closed extension of that field, $P_M$ contains $E(M)$, and
\begin{equation}\label{eq:num}
                  K_V-\beta g^*A\quad\text{is pseudoeffective}
\end{equation}
for every morphism $g\colon V\to M$ from a smooth integral projective variety generically finite onto a positive-dimensional image meeting $M\setminus P_M$.
\item[\Alg\quad Absolute geometric algorithm.]
There is one halting algorithm taking the field presentation and an embedded smooth geometrically integral projective variety of arbitrary dimension. It decides general type and, in the positive-dimensional affirmative case, computes a finite extension with its embedding of $K$ (possibly the identity), equations of $P_M$ and a rational $\beta>0$ as in \Num\ for the given embedding.
\end{description}
Here $K$ ranges over all finitely generated fields of characteristic zero. Thus $\Alg\Rightarrow\Num\Rightarrow\GLang$, the last implication by taking a field of definition of a smooth complex variety. The estimate \Num\ also follows from~\cite[Theorem~14.1]{V} by taking the empty boundary, working first over $\overline K$ and descending the finite data.

\paragraph{How the absolute results supply these inputs.}
Apply \Cref{prop:dense} to $(M,\varnothing)$ with the promise that $K_M$ is big. Its output $P_M$ contains $E(M)$ over every algebraically closed extension. Indeed, if a positive-dimensional integral $Y$ meets the complement, take $g$ to be a resolution of $Y$ followed by inclusion. Then $K_V$ is the sum of the pseudoeffective class in \eqref{eq:num} and the big class $\beta g^*A$. Hence $Y$ is of general type. This proves the containment without a test on the components of $P_M$.
To remove the promise, \Cref{prop:adjoint} under \GM\ decides whether $\kappa(M)=\dim M$. Equivalently, \Cref{thm:main} with empty boundary gives \Alg\ with $P_M=E(M)$ and no field extension. The double-cover argument below only needs the containment.

\subsection{Gluing the strata of the pair algorithm}\label{sec:familyinput}

We use \Cref{thm:family} with $\mathcal D=\varnothing$ and thus its input \GM. Apply \Cref{lem:split} and the operations of \applink{app:operations} to the original family. On a finite cover of a stratum, write the presenting families as $Y_j\to U$. Their geometric fibers are integral as schemes, even when the original fibers have multiplicities. Give each $Y_j$ the induced polarization. Refine the strata on the cover by the partitions returned by \Cref{thm:family} for these finitely many families.

Let $F$ be the union in $\XX$ of the constructible images of the resulting closed sets on the refined strata. Fix a geometric parameter $\bar b$ and put $T=\XX_{\bar b}$. The cover has a point $u$ above $\bar b$ in the same algebraically closed field. For each such lift,
\[
                        E(T)=\bigcup_j E((Y_j)_u).
\]
Every witness in $T$ lies in a member of the finite presentation, and the inclusion of a presenting member in $T$ preserves each witness. Conversely any point of a constructible image over an algebraically closed field admits a lift over that field, by the existence of a closed point in a nonempty finite type fiber. Thus $F$ has exactly the required geometric fibers. By \Cref{prop:closure}, $\overline F$ is still exceptional. It follows that
\[
                 \EE=(\overline F)_{\red}.
\]
All the strata enter $F$ before we take its closure. For instance, a vertical line supported over a single parameter can be invisible on the generic fiber, as in \Cref{ex:reduction}.

Take $b_0$ to be the minimum of $1$ and the coefficients for all positive-dimensional general-type strata of the presentations. A map as in \eqref{eq:divisor} has integral image in one of the $(Y_j)_u$ and factors through it since the source is reduced. The image meets the complement of that member's exceptional locus, so the member is of general type. Its bound \eqref{eq:positive} applies, and decreasing the coefficient adds a nef class. Taking degrees for $V=C$ and $S=0$ gives \eqref{eq:relativecurve}. Saturation and radicals compute the indicated closure, projective elimination gives $\pi(\EE)$ and substitution followed by radicals gives the inverse image under a section. The results agree on overlaps by their geometric description. This proves the computational conclusion of \Cref{thm:algorithm} under \GM\ without increasing the fiber dimension.

\subsection{Uniformity from individual varieties}

\begin{proposition}\label{prop:uniform}
Under \Num, for every $\pi$ and $H$ in \Cref{thm:algorithm} there is a single rational $b_0>0$ such that on every geometric fiber $T$,
\begin{equation}\label{eq:divisor}
                     K_V+S-b_0g^*H\quad\text{is pseudoeffective}
\end{equation}
whenever $V$ is smooth integral projective, $S$ is a reduced simple normal crossings divisor, possibly empty, and $g\colon V\to T$ is generically finite onto a positive-dimensional image meeting $T\setminus E(T)$. Under \Alg\ one can compute $b_0$ and all the ideals of \Cref{thm:algorithm}.
\end{proposition}
\begin{proof}
We follow the recursion of \Cref{sec:relative}, using \Num\ on the smooth projective $M$ in \Cref{prop:bound}. Its morphism $h\colon M\to\PP^N$ comes from the resolution of the projective closure and the ambient projection. Choose $A$ very ample with $A-h^*\OO(1)$ globally generated, for instance the sum of a very ample class and $h^*\OO(1)$. Use this $A$ in \eqref{eq:num}. We show that the $\beta$ supplied at this step works away from $P$ in \eqref{eq:containing}.

Suppose $g(V)$ meets the complement of $P$ on the chosen component. Lift rationally through $r$, then choose a geometric lift of the base point to the double cover. This gives a rational lift to $M$, regular over the isomorphism open. On a resolution $p\colon V'\to V$ of its graph, the resulting $g'\colon V'\to M$ is generically finite onto its image, which meets $M\setminus P_M$ by \eqref{eq:containing}. The two maps to $\PP^N$ agree on a dense open, hence everywhere. With the marking set equal to zero, the identity
\[
 K_{V'}-\beta p^*g^*H
     =(K_{V'}-\beta (g')^*A)+\beta(g')^*(A-h^*\OO(1))
\]
shows that the left side is pseudoeffective by \eqref{eq:num} and global generation of $A-h^*\OO(1)$. The descent argument in \Cref{lem:lift}, applied to the two maps to $\PP^N$ with empty boundary, gives pseudoeffectivity of $K_V-\beta g^*H$. Adding $S$ preserves pseudoeffectivity.

If the image is contained in $P$, the morphism factors through its reduced fiber because $V$ is reduced. Equation~\eqref{eq:recursion} gives exactly the hypothesis for the next call. At a reducible fiber choose a presenting component containing the integral image. Its exceptional locus is contained in that of the original fiber. Thus a component containing the image cannot itself be a positive-dimensional variety failing the general-type test. Zero-dimensional stops admit no such map. Take the minimum of all the positive coefficients in the finite recursion, using $1$ for an empty list. A decrease in the coefficient adds a nonnegative multiple of a globally generated class.

Under \Alg, use \applink{app:operations} for the finite presentations, shrinking and resolution steps. Decide the generic type by running the test on the smooth model over a finite extension of the base function field, itself an explicitly presented finitely generated field. By \Cref{lem:witness} there is no further infinite sequence of tests of plurigenera. For a point base take the identity cover. In positive base dimension enumerate $l\ge1$ and a section of $2lL$ together, allowing finite extensions. Require that the section not vanish identically on $B_0$ and that its pullback cut out a nonempty smooth subscheme of codimension one on $Y$. Only then test general type of $M$ by \Alg. These conditions ensure smoothness and geometric integrality by the local equation in \Cref{lem:double}. The lemma guarantees success. Use \Alg\ again for \eqref{eq:containing} and \eqref{eq:num}. The complement where the required fiber dimension bound fails is computable, so the recursion has the same strict decreases as before.

The construction returns finitely many constructible pieces. Close each by saturation and take the reduced union. By \Cref{prop:closure} this is exact. Compute the projective image by elimination and the section inverse image by substitution, taking radicals. Work on each chart of the original base. Uniqueness on overlaps gives the global ideals, and the minimum of the chart constants works everywhere.
\end{proof}

\begin{proof}[Proof of \Cref{thm:algorithm}]
Take $S=0$ and $V=C$ in \Cref{prop:uniform}. Every nonconstant map of a projective integral curve is generically finite onto its image. A pseudoeffective divisor on a smooth curve has nonnegative degree. This gives \eqref{eq:relativecurve}.
\end{proof}

\subsection{A direct cutoff for smooth surfaces}\label{sec:cut}

For a smooth surface known to be of general type, only the degree cutoff in \Cref{prop:cutoff} is needed. We spell out the part used here.

\begin{quote}
\textbf{\Cut.} Given an embedded projective family over an integral base with smooth geometrically integral generic surface of general type, compute a nonempty base open and an integer $e\ge1$ such that in each geometric fiber there every integral curve of geometric genus at most one is contained in a proper hypersurface section of degree at most $e$.
\end{quote}

The generic fiber is understood geometrically. Shrink first to smooth integral fibers.
To obtain \Cut\ from \Cref{prop:cutoff}, take the empty boundary and apply the result to the normalization of an integral curve $C$ of geometric genus at most one, with empty marking. If no proper section of degree at most $d_0$ contained $C$, the conclusion \eqref{eq:cutoff} would give
\[
                  0<\beta\deg_H C\le 2g(\widetilde C)-2\le 0 .
\]
Thus $e=d_0$ works on the computed open. The auxiliary finite surjective cover in \Cref{prop:cutoff} suffices because every geometric point lifts. This argument uses only the promise of general type, independently of \GM\ and \Surf.

\begin{proposition}\label{prop:cut}
Under \Cut, for a family whose geometric fibers are smooth integral projective surfaces of general type, one can compute $\EE$, its image and the section tests of \Cref{thm:algorithm}, and list the exceptional curves on each fiber given by an exact parameter over a presented finitely generated extension. This needs neither a general-type decision procedure in higher dimensions nor \Surf.
\end{proposition}
\begin{proof}
Apply \Cut\ and repeat over the lower-dimensional discarded bases. On a resulting piece, form the incidence family of all hypersurface sections of degrees $1,\ldots,e$ whose defining forms do not vanish identically on the fiber. This last condition is constructible by elimination. Each nonempty section is a divisor on the integral surface, so a curve contained in the section is one of its components. For a surface of degree $\delta$, each such curve has degree at most $e\delta$, including when the section has multiplicities. In particular, a degree-$d$ hypersurface in $\PP^3$ gives the bound $ed$.

Use \Cref{lem:split} and \applink{app:operations} on the incidence family, retaining the one-dimensional components of geometric genus at most one. Compute the genus on the smooth generic models of the curves by their Hilbert polynomials and keep it constant on the chosen strata. Project their supports to the total space. These images are exceptional and exhaust the exceptional points by \Cut\ and general type of the surface itself. By \Cref{prop:closure} they give the exact closed locus after closure.

For finiteness on a fixed fiber, a finite type family of such curves cannot dominate the surface. Indeed, stratify the form parameters into integral locally closed pieces with flat geometrically integral presenting families as in \applink{app:operations}. Each total space is then the closure of its generic member. If the union were dense, one piece would have dominant evaluation and would give, on resolving its generic curve, precisely the differential contradiction in the reverse implication of \Cref{thm:closed}. That argument works over any algebraically closed field of characteristic zero. Thus the locus on the fiber is proper, and its irreducible components are the desired curves. Decompose geometrically to output their equations over finite extensions of the given field.
\end{proof}

\section{Entire curves and hyperbolicity through dimension two}\label{sec:surfaces}

Let $T$ be a reduced complex projective scheme of dimension at most two. Maps from reduced spaces see only the reduction. We first identify the points on entire curves. Only one inclusion uses \Surf. We then give the metric argument on a possibly singular space and the independent algebraic criterion.

\subsection{Lifting an entire curve}

Suppose a holomorphic map $f\colon\C\to Y$ meets an open where a rational map $\rho\colon Y\dashrightarrow Z$ of projective integral varieties is regular. Then $\rho f$ extends holomorphically over the exceptional parameters. Choose homogeneous coordinates of $\rho$ of one degree that do not all vanish at some point of the image in this open. Clear denominators in an affine neighborhood of that point and homogenize. Their pullbacks are sections of one line bundle on $\C$ with discrete common zero set. In a local trivialization divide by the minimum common vanishing power of a local parameter. The resulting coordinates give a holomorphic extension, landing in $Z$ by closedness. In particular a lift through a projective birational morphism agrees with the original map after projection everywhere, by continuity.

\begin{proposition}\label{prop:ent}
Under \Surf, $\operatorname{Ent}(T)\subseteq E(T)(\C)$. The opposite inclusion holds without \Surf.
\end{proposition}
\begin{proof}[Proof of the first inclusion]
The Zariski closure $Y$ of the image of a nonconstant entire curve is irreducible. Otherwise $\C$ would be a finite union of proper closed analytic subsets. If $\dim Y=1$, lift to the normalization. A compact Riemann surface of genus at least two has universal cover the disk, so such a lift would be constant by Liouville's theorem. Thus the geometric genus is at most one.

If $\dim Y=2$ and $Y$ is of general type, lift to a smooth projective resolution by the preceding argument. The lift is dense there since the proper image of a closed subset of smaller dimension cannot contain the original dense image. This contradicts \Surf. In all possible cases $Y$ itself witnesses membership in $E(T)$.
\end{proof}

\subsection{Reaching every point of an exceptional surface}

Every point of an integral curve of geometric genus at most one is on an entire curve. Choose a preimage on the normalization and use an affine line in $\PP^1$ through this preimage or the universal covering map of an elliptic curve. For surfaces we first give an algebraic way of reaching points lost in a birational modification.

\begin{lemma}\label{lem:move}
Let $Y$ be an integral complex projective surface birational to a smooth projective surface $Y_0$ with a one-parameter algebraic family of distinct integral curves of geometric genus at most one. Then every point of $Y$ lies on an integral curve of geometric genus at most one.
\end{lemma}
\begin{proof}
Use an integral parameter curve and a smooth projective model $A$ of it, taking a finite extension of its function field if needed to define the geometric generic member. The generic member is geometrically integral of geometric genus at most one, as can be seen by spreading out its normalization over a parameter open and reading the genus on the smooth fibers. The complement of the common isomorphism open contains only finitely many curves on $Y_0$, so the generic member meets the open. Its strict transform in $Y$ has the same geometric genus. Take the reduced Zariski closure $Z$ of this transform in $Y\times A$.

The projection $Z\to Y$ is dominant. On the common open the moving members sweep out infinitely many distinct curves, which cannot lie in a proper closed subset of a surface. Since $A$ is projective, the projection is surjective. For $y\in Y$ choose $(y,a)\in Z$. By \Cref{lem:tak}, each component of $(Z_a)_{\red}$ through $y$ is a curve of geometric genus at most one. This includes points outside the common open.
\end{proof}

\begin{proof}[Proof of the reverse inclusion in \Cref{prop:ent}]
It remains to consider an integral surface $Y\subseteq T$ not of general type. Resolve it and pass to a smooth minimal model $Y_0$. We use the classification recorded in~\cite[Theorem~1.1.3, Remark~1.1.4, \S1.1]{CDL}.
\begin{itemize}[leftmargin=1.6em]
\item In Kodaira dimension $-\infty$ use a pencil of lines in the plane or the fibers of a ruling. In Kodaira dimension one use the genus-one fibration.
\item In Kodaira dimension zero a bielliptic surface has a genus-one fibration, and an Enriques surface has a genus-one pencil~\cite[Proposition~1.1.12 and Corollary~2.3.4]{CDL}.
\item On a projective K3 surface take an integral curve of geometric genus one by Chen, Gounelas and Liedtke~\cite[Theorem~A]{CGL}. By their Lemma~6.3 and its proof it moves in a one-dimensional family of integral curves of geometric genus one. Their erratum~\cite{CGLe} concerns a regeneration argument in positive characteristic for genus at least two and leaves these inputs intact.
\end{itemize}
In each case \Cref{lem:move} applies. The remaining minimal model is an abelian surface $A$. Here a covering family of low-genus algebraic curves need not exist.

Write the resolution and its minimal contraction as
\[
                    A\xleftarrow{\ p\ } R\xrightarrow{\ q\ }Y .
\]
By factorization for smooth surfaces~\cite[Tag \stacks{0C5Q}]{Stacks}, $p$ is a sequence of point blowups. Fix $y\in Y$, choose $r\in q^{-1}(y)$, and set $a=p(r)$. The reduced fiber of $p$ over $a$ is a point or a connected union of rational curves, by induction on the blowups. If its image under $q$ has positive dimension, $y$ belongs to the image of a noncontracted component. Indeed, from any contracted component through $r$ follow a chain to the first noncontracted one. Every intervening component maps to $y$. The nonconstant image of the last rational curve has rational normalization and supplies the desired entire curve.

Otherwise $q(p^{-1}(a))=\{y\}$. Choose a lift of $a$ to the universal cover $\C^2$ of $A$. Join it by a complex affine line to a lift of a different point in the common isomorphism open of $A,R,Y$. The resulting entire curve in $A$ lifts holomorphically to $R$ by the preceding coordinate argument for $p^{-1}$. Its composition with $q$ hits $y$ over the first parameter, and is nonconstant near the second since the covering map is locally biholomorphic and both birational maps are isomorphisms there.
\end{proof}

\subsection{The metric criterion on a projective scheme}

We include the compactness argument underlying Brody's criterion, following the reparametrization in~\cite[\S1]{Duval}. Use the Fubini--Study metric in a projective embedding, measuring derivatives in the ambient tangent bundle. The Kobayashi pseudodistance is the infimum of sums of disk distances over chains of holomorphic disks. Two points of an irreducible component lift to a connected smooth projective resolution, where they can be joined by a finite chain of coordinate disks. Project the chain down and concatenate along intersecting components. The pseudodistance is thus finite within each connected component. We use distance $+\infty$ across components and regard the empty space as hyperbolic.

If a nonconstant entire curve exists, two distinct points have zero pseudodistance by holomorphic contraction and the vanishing of the pseudodistance on $\C$. Conversely, if all disks $\phi\colon\mathbb D\to T$ have $\|\phi'(0)\|\le M$ for some $M>0$, composing with disk automorphisms gives
\[
                       \|\phi'(z)\|\le M/(1-|z|^2).
\]
Integration and the triangle inequality show that the chain pseudodistance dominates $1/M$ times the ambient distance, with disk length element $|dz|/(1-|z|^2)$.

If no such bound exists, take $\|\phi_j'(0)\|\to\infty$. On $|z|\le r=1/2$ maximize $(r-|z|)\|\phi_j'(z)\|$ at $a_j$. Set $D_j=\|\phi_j'(a_j)\|$ and $R_j=(r-|a_j|)D_j/2$. Then $R_j\to\infty$ by comparison at zero. On $|w|\le R_j$ the disks
\[
                      \psi_j(w)=\phi_j(a_j+w/D_j)
\]
have derivative norm at most two by maximality, and norm one at zero. Compactness and diagonal extraction give a locally uniform limit in the closed set $T$. In local projective charts the limit is holomorphic and first derivatives converge. The limit is nonconstant. This proves the equivalence of Kobayashi and Brody hyperbolicity, including at singular points.

\subsection{The genus--degree criterion}

We use algebraic hyperbolicity in the sense of a positive bound \eqref{eq:relativecurve} for all nonconstant maps of smooth projective integral curves to $T$. Testing normalizations of integral curves suffices by Riemann--Hurwitz, since degrees multiply on passage to a cover. The property is independent of the very ample bundle, since for two such bundles $H,H'$ one has $mH-H'$ globally generated for $m$ sufficiently large.

\begin{lemma}\label{lem:ab}
If $E(T)\ne\varnothing$, then $T$ fails this genus--degree criterion.
\end{lemma}
\begin{proof}
A rational curve or a curve of geometric genus one violates the inequality. By the classification and \Cref{lem:move} the remaining case is a surface $Y\subseteq T$ with a birational map $\phi\colon A\dashrightarrow Y$ from an abelian surface. The indeterminacy set $I$ is finite by normality and properness. The pullback of $H$ on $A\setminus I$ extends to a line bundle $L$ on the smooth surface $A$, by taking the closure of a divisor representative. Coordinate sections extend across the missing points by normality. A hyperplane meeting the common open properly gives a nonzero effective divisor in $|L|$, so $L\cdot C>0$ for a smooth integral very ample curve $C\subset A$.

For each $m\ge1$, choose a translation $a_m$ such that $[m]C+a_m$ avoids $I$. The excluded translations form a finite union of curves. The morphism
\[
        u_m\colon C\longrightarrow T,\qquad x\longmapsto\phi([m]x+a_m)
\]
has $\deg u_m^*H=m^2(L\cdot C)$. Indeed, translation acts trivially on cohomology and multiplication by $m$ acts on $H^2(A,\Z)=\bigwedge^2 H^1(A,\Z)$ by $m^2$. In particular the maps are nonconstant and the source genus is fixed while the degrees tend to infinity.
\end{proof}

\begin{proof}[Proof of \Cref{thm:surf}]
Part (i) follows from \Cref{prop:ent} and the metric criterion. For (ii), if $E(T)=\varnothing$, take a finitely generated field of definition and apply \Cref{prop:uniform} to a point base, using its assertion over all algebraically closed extensions. The converse is \Cref{lem:ab}. Under \Alg\ the ideal and emptiness test in (iii) follow from \Cref{thm:algorithm}. If every surface component is of general type, its exceptional locus is proper by \Cref{prop:bound} over a point. Each witness is then a curve of geometric genus at most one. The closed union has dimension at most one, and every one-dimensional irreducible component is such a curve since any witness through a point away from other components lies in it. Conversely every witness curve is a component. Geometric decomposition thus gives exactly the list, also for a reducible scheme with lower-dimensional components.
\end{proof}

\subsection{A conditional arithmetic consequence}\label{sec:arith}

For this paragraph alone assume also the finiteness assertion of~\cite[Theorem~C(i)]{V}. For a projective scheme $T$ of dimension at most two over a finitely generated field $K$ of characteristic zero we then have
\begin{equation}\label{eq:arith}
 E(T_{\overline K})=\varnothing
 \quad\Longleftrightarrow\quad
 T(F)\text{ is finite for every finitely generated field extension }F/K .
\end{equation}
For the forward implication, make a finite extension defining the geometric components and take a compositum with $F$. The positive-dimensional components are geometrically integral of general type with empty exceptional locus. Apply the indicated input to each, and include the finitely many points on zero-dimensional components.

For the converse embed $\overline K$ into $\C$. If the exceptional locus is nonempty, the preceding classification gives a curve of geometric genus zero or one or a surface birational to an abelian surface. All chosen models, parametrizations, origins and maps can be defined after a finitely generated extension $L/K$. A rational curve gives infinitely many distinct images on an open of $\PP^1(L)$. In the other cases let $A$ be the elliptic normalization or the abelian surface, put $F=L(A)$ and let $\eta\in A(F)$ be its generic point. The points $[m]\eta$, $m\ge1$, all meet the open of birational isomorphism by dominance and are distinct because $[m-n]$ is finite surjective for $m\ne n$. Their images give infinitely many $F$-points. Equation~\eqref{eq:arith} concerns finiteness separately for each extension. It supplies no algorithm for listing rational points.

\section{From very general to general parameters}\label{sec:applications}

A very general complex parameter lies outside a countable union of proper closed sets. A general parameter lies in a nonempty Zariski open. In an irreducible complex variety a nonempty open cannot be covered by countably many proper closed sets. Indeed, descend the variety, the open and all the exclusions to one countable algebraically closed subfield and realize a generic point over it in $\C$ by embedding the function field. This distinction matters for finding rational equations. Countably many closed exclusions could remove every rational parameter.

\subsection{Surfaces in projective three-space}

Let $B_d\subset\PP H^0(\PP^3,\OO(d))$ be the open parametrizing smooth hypersurfaces. Its universal family and hyperplane polarization are defined over $\Q$.

\begin{proof}[Proof of \Cref{cor:surfaces}]
For $d\ge5$ adjunction gives $K_X=(d-4)H$ on every smooth member. Thus $E(X)$ is exactly the union of integral curves of geometric genus zero or one. For a very general member every curve has degree $dk$ for a positive integer $k$ by Noether--Lefschetz \mbox{\cite[p.~31, Theorem~$(*)$]{GH}}, and the bound of Coskun and Riedl~\cite[Theorem~1.4 and the discussion preceding it]{CR} is
\[
                       2g-2\ \ge\ dk(d-5)+k>0 .
\]
In particular, at $d=5$ this gives a coefficient $1/5$ relative to degree. Thus at least one smooth member contains no such curve.

Apply \Cref{prop:cut} with the cutoff just obtained from \Cref{prop:cutoff}. The exceptional points in the universal family form a computable closed set over $\Q$. Its image under the projective structure map is exactly the bad locus in $B_d$. The complement is therefore the desired nonempty open. One can also deduce openness from \Cref{thm:closed} under \GLang\ and compute the same ideal via \Cref{thm:algorithm} under \Alg.

In the full projective parameter space take the closure of the bad locus and add the discriminant of singular hypersurfaces, computed by projecting the singular-point incidence. The resulting set cuts out the complement of our open. Enumerate nonzero integer coefficient vectors in order of increasing maximum absolute value and test membership. Rational points are Zariski dense in projective space over $\Q$, so the search stops. Finally, under \Surf, \Cref{thm:surf}(i) identifies the open pointwise with the Kobayashi hyperbolic locus.
\end{proof}

Guo, Hou and Xie discuss the very general case in their first version~\cite[v1, p.~3]{GHX}. Their revision~\cite[v3, Theorem~1.4 and its proof on pp.~23--24]{GHX} establishes hyperbolicity on a nonempty Zariski open for every $d\ge5$. They bound the degrees over a dense open and use properness of stable maps there. Our computation retains the discarded parameters as well. It gives equations for the incidence of a surface and a point on a curve of geometric genus at most one, including over the remaining strata. Its projection detects every bad smooth parameter. The identification with the analytic condition uses \Surf. For comparison, Xie and Zhao~\cite[Theorems~A--C]{XZ} study general surfaces via relative differentials and give the range $d\ge18$. Cui, Hou, Liu and Xie~\cite[Theorem~1.1 and the paragraph following it]{CHLX} treat degrees 15 and 16 and discuss the resulting range $d\ge15$.

The open is proper. The smooth Fermat surface $\sum_{i=0}^3 x_i^d=0$ contains the line
\[
              x_0=\lambda x_1,\qquad x_2=\mu x_3,\qquad
              \lambda^d=\mu^d=-1 .
\]
For $1\le d\le4$ the canonical class is not big, so every point lies on a nonconstant entire curve by the unconditional inclusion of \Cref{prop:ent}. This gives the lower side of the degree threshold without \Surf.

\subsection{The threshold for complete intersections}

Use the open $B$ in the product of projective spaces of equations of degrees $d_1,\ldots,d_c$ in $\PP^n$ parametrizing smooth complete intersections of codimension $c$. It is irreducible and nonempty by successive Bertini in the range below. Write $d=\sum_i d_i$. The next two applications use the indicated very general results of Bastianelli and Pacienza~\cite{BP}.

\begin{corollary}\label{cor:ci}
Suppose $c\ge1$, $1\le d_1\le\cdots\le d_c$ and $n\ge\max\{2c+3,c+7\}$.
\begin{enumerate}
\item For $d\ge2n-c-1$, under \GLang\ and the Lang part of~\cite[Corollary~B]{BP}, $B^{\gt}$ is a nonempty Zariski open defined over $\Q$. Under \Num\ it has a common positive coefficient in \eqref{eq:relativecurve} for the hyperplane polarization. Under \Alg\ the complement and a coefficient are computable.
\item For $d\le 2n-c-2$ every geometric member contains a line. In particular $B^{\gt}$ is empty.
\end{enumerate}
\end{corollary}
\begin{proof}
First assume $d_i\ge2$. In (i), the cited result gives the all-subvarieties condition at a very general parameter under exactly the dimension restriction used here. The conclusion follows from \Cref{thm:closed,prop:uniform}. If there are $r$ linear equations, fix independent ones and restrict the remaining equations to their intersection. Restriction of forms is surjective. Each of $n,c,d$ decreases by $r$, so the hypotheses and threshold persist. One good member in this linear subspace suffices for nonemptiness. If all equations are linear, the intersections are positive-dimensional linear spaces and only (ii) applies.

For (ii) we give a direct verification valid also with linear equations. In the affine space of tuples of forms, the condition of containing a line is closed by projection from the Grassmannian incidence. We prove dominance of that projection by its differential. The incidence is a vector bundle over the Grassmannian since restriction to a line is surjective in every degree.

Fix the line with coordinates $u,v$ and normal coordinates $z_1,\ldots,z_{n-1}$. Take $F_i=\sum_j z_j G_{ij}(u,v)$ with $\deg G_{ij}=d_i-1$. Moving the line by $z_j=a_j u+b_j v$ gives the first-order restriction map
\[
      ((a_j,b_j))_j\ \longmapsto\
      \left(\sum_j(a_j u+b_j v)G_{ij}\right)_{i=1}^c.
\]
Surjectivity allows one to cancel the restriction of any variation of the equations, hence gives surjectivity of the incidence projection differential.

In the $i$th summand list the $d_i+1$ monomials by increasing exponent of $v$. Pair consecutive monomials. For each pair use one column $j$ with sole nonzero entry their common factor of degree $d_i-1$. A list of odd length leaves one endpoint. Pair up the odd lists, leaving $u^{d_i}$ at the start of one list and $v^{d_h}$ at the end of the other. Use one shared column with entries $u^{d_i-1}$ and $v^{d_h-1}$. Modulo the already spanned monomials its two multiples give precisely the missing endpoints. A lone unused endpoint takes one further column. This uses
\[
                        \left\lceil(d+c)/2\right\rceil\le n-1
\]
columns. The projection is therefore dominant by the smoothness criterion at this point. Its image is closed, so every tuple over an algebraically closed field contains a line. Over a smaller field the line need only exist after extension of scalars.
\end{proof}

\subsection{When the exceptional locus is swept out by lines}

Let $L(X)$ be the union of all lines in $X$. Even when the all-subvarieties condition fails identically, it is possible to determine the exceptional locus on an open set of parameters.

\begin{proposition}\label{prop:lines}
Assume \GLang. If $E(X)=L(X)$ for a very general member of a smooth complete intersection family as above, the equality holds throughout a nonempty Zariski open of the parameter space. Under \Alg\ one can compute such an open and decide equality on any given member with an exact presentation.
\end{proposition}
\begin{proof}
The relative set of points on lines is a closed set $\mathcal L\subseteq\XX$ by the projective point--line incidence. Always $\mathcal L\subseteq\EE$. The image of $\EE\setminus\mathcal L$ in the parameter space is constructible. If dense, it contains a nonempty open, contradicting the very general equality over $\C$. Delete the closure of this image. The operations are effective under \Alg, and equality on any single member is a test of closed supports. This argument gives an open of equality. The constructible image need not be treated as closed.
\end{proof}

For an explicit range take $2\le d_1\le\cdots\le d_c$, $d>n+1$, $n-c\ge2$, and suppose that for $1\le k<n-c$,
\begin{equation}\label{eq:BP}
 d\ge n+2+\left\lfloor\frac{n-c-k+1}{2}\right\rfloor,\qquad
 \sum_{i=1}^{c}\frac{d_i(d_i+1)}2-(d_1+d_c)\ge3n-k-1 .
\end{equation}
Assume Theorem~E of~\cite{BP} with $a=1$. The variety $X$ itself is of general type by adjunction. For a positive-dimensional proper integral $Y\subset X$ not of general type and a resolution $\nu\colon\widetilde Y\to Y$, we have
\[
                   H^0(\widetilde Y,K_{\widetilde Y}-\nu^*\OO_Y(1))=0 ,
\]
since otherwise the canonical class is a big class plus an effective one. Under \eqref{eq:BP} the cited theorem puts each such $Y$ on the union of lines for very general parameters. There are only finitely many dimensions to consider. Thus \Cref{prop:lines} applies. For example, for a degree-$13$ hypersurface in $\PP^8$, the strongest conditions occur at $k=1$ and read $13\ge13$ and $91-26\ge22$. Every geometric member contains a line by \Cref{cor:ci}(ii), and on the resulting open the lines account for the entire exceptional locus.

\section{Scope and further questions}\label{sec:end}

A family presents two distinct difficulties. One has to recognize the components that belong in the exceptional locus and then control their limits. For log pairs the first task leads to a finite stratification. The example of three markings confined to a single fiber shows why the second task can fail with a varying boundary. With empty boundary, \Cref{prop:closure} handles the second task independently of the method used for the first.

\begin{table}[htbp]
\small\centering
\renewcommand{\arraystretch}{1.11}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Conclusion & Sufficient argument or input\\
\midrule
Exact ideal for a pair, and strata in a family &
Adjoint test with \GM\ and incidence recursion (\Cref{thm:main,thm:family})\\[3pt]
Prescribed limits with empty boundary &
The component inequality \eqref{eq:tak} and curve selection (\Cref{prop:closure})\\[3pt]
A closed locus for all projective families &
Equivalent to \GLang\ by \Cref{thm:closed}\\[3pt]
One positive coefficient in a family &
The numerical estimate \Num\ suffices (\Cref{prop:uniform})\\[3pt]
Equations on the total space and a coefficient &
The strata under \GM, or the weaker absolute algorithm \Alg\ (\Cref{sec:effective})\\[3pt]
Low-genus incidence for smooth surfaces of general type &
The cutoff \Cut\ from \Cref{prop:cutoff} and specialization (\Cref{prop:cut})\\[3pt]
Identification with the entire-curve locus in dimension at most two &
The surface assertion \Surf\ for one inclusion, and classification for the other (\Cref{prop:ent})\\
\bottomrule
\end{tabularx}
\caption{Dependence of the conclusions. After the first row we take the boundary to be empty. In particular, the low-genus incidence calculation uses neither \GM\ nor \Surf.}
\label{tab:status}
\end{table}

\paragraph{Recognizing bigness.}
On the promise that a log canonical class is big, the dense-open construction and the transfer of its coefficient do not use \GM.
To compute the exact locus, we also have to recognize when a discarded component fails the bigness test.
Any dimension-uniform decision procedure for this test on smooth pairs with reduced simple normal crossings boundary could replace \Cref{prop:adjoint} for the ideal and coefficient in \Cref{thm:main}.
To specialize such a procedure as in \Cref{sec:families} one needs certificates that can be verified on every geometric fiber of a computable open.
Computing the log Kodaira dimension in the non-big case is a further task.

\paragraph{Bounds and equations.}
Our algorithms give no useful running-time estimate.
The choice of the twist in \Cref{sec:twist} can produce a large degree even before the first incidence variety is formed.
The search for a birational comparison has no prescribed stopping size.
Can the degree of the final reduced locus be bounded without passing through the full spaces of forms in \eqref{eq:incidence}?
For a fixed pair and polarization, can one approximate the supremum of admissible coefficients in \eqref{eq:positive} with a certified error?

\paragraph{Surfaces and higher dimensions.}
The proof for quintics gives a terminating search.
Writing down the universal quintic ideal and exhibiting an explicit example remain computational problems.
Effective bounds small enough to write down such equations would be of interest.
In higher dimension, \Cref{prop:lines} gives a constructible equality condition. When is its entire parameter locus open?
The complete-intersection results concern algebraic subvarieties and degree estimates. A higher-dimensional characterization by entire curves remains outside their scope.

\clearpage
\appendix
\section{The pole calculation}\label{app:poles}

This appendix proves \Cref{lem:poles} following \cite[\S14.3]{V}.
The two estimates use the same formal inverse but different displacements.
For derivatives the base is allowed to move and the displacement is scaled.
For the polynomial coefficients we keep the base fixed and prescribe arbitrary positive slots.

\subsection{A denominator bound over a discrete valuation ring}

Use the special fiber notation of \Cref{sec:projection}.
Let $A$ be a discrete valuation ring over $k_p$ with fraction field $L$, and let an integral log jet with generic base outside $B$ have underlying lifted point $q$ over $W_{m+1}(A)$.
Choose adapted \'etale coordinates at its center and a projective chart at the projected center.
Write $J$ for the Jacobian of the lifted projection in these coordinates at $q$ and set
\[
 d=\det J,\quad u=(\det J)_0,\quad
 v=\prod_{i\le l} z_{i0}.
\]
The subscript zero denotes slot zero.
The elements $u,v$ are nonzero and give local equations of $R,D$ evaluated at the base of the jet.
An empty product is one.

In the chosen coordinates the projection has a formal expansion at $q$ over $W_{m+1}(A)$ with linear part $J$.
This follows by formal \'etaleness, expanding in independent ordinary coordinate displacements.
Over $W_{m+1}(L)$ the element $d$ is invertible.
The homogeneous term of degree $\nu\ge1$ in the inverse expansion has denominator dividing $d^{2\nu-1}$.
For $\nu=1$ use the adjugate matrix.
A nonlinear term in the recursion uses $r\ge2$ previously computed terms of positive degrees summing to $\nu$.
Their denominators contribute exponent at most $2\nu-r$, and the final multiplication by $J^{-1}$ adds one.
Composition with any integral series with zero constant term preserves this upper bound.

For the slot filtration of \eqref{eq:pure} write $N=[u]-d\in I_1$.
If $T\in I_l$ and $l\le m$, then for every $b\ge1$,
\begin{equation}\label{eq:clear}
                    [u]^{b+m-l}T=(d+N)^{b+m-l}T\in d^b I_l .
\end{equation}
Indeed $N^{m-l+1}T=0$.
The same identity holds with polynomial variables adjoined and after truncating at any level $j$ in place of $m$ with $l\le j$.

\subsection{Displacing the base}

Take the full Witt translation in homogeneous coordinates
\[
            x_0\longmapsto x_0,\qquad
            x_i\longmapsto x_i+\mathbf Z_i x_0\quad(1\le i\le n).
\]
In the chosen projective chart its displacement from the projection of $q$ is an integral series with zero constant term in the Witt inputs, since the new chart denominator is a unit at zero.
Substitute in their slots
\begin{equation}\label{eq:scaled}
             Z_{j,i}=(u^{m+1-j}v)^{p^j}Y_{j,i}.
\end{equation}
We claim that the resulting inverse displacement is integral and divisible by $[v]$.

For precision, work for each $a\ge1$ over the Witt ring of $A[Y]/(Y)^a$ and first evaluate the inverse series after extending coefficients to $L$.
The ideal of Witt vectors vanishing upon setting $Y=0$ is nilpotent, since its zeroth slot lies in a nilpotent ideal and $I_1^{m+1}=0$.
Thus the evaluation is finite.
In a degree-$\nu$ term distribute the inputs using \eqref{eq:pure}.
A product of pure inputs at levels $j_1,\ldots,j_\nu$ belongs before scaling to $I_l$, $l=\sum j_i$.
It vanishes for $l>m$.
Otherwise the scaling multiplies that product in the Witt ring by
\[
                        [u]^{\nu(m+1)-l}[v]^\nu .
\]
Since $m\ge1$, we have
$\nu(m+1)-l\ge(2\nu-1)+m-l$.
Apply \eqref{eq:clear} with $b=2\nu-1$ to clear the denominator, leaving a multiple of $[v]$.
The integral quotient by $[v]$ still vanishes at $Y=0$, as can be seen over $L$.
The lifts obtained from the displaced coordinates exist by formal \'etaleness and agree under truncation by uniqueness over $L$ and injectivity of the coefficient extensions.

For a boundary coordinate the old value is $[z_{i0}]\widehat z_i$.
As $z_{i0}$ divides $v$, the new one is $[z_{i0}]r_i$ with $r_i|_{Y=0}=\widehat z_i$.
Its base value is $z_{i0}(r_i)_0$ where $(r_i)_0$ is a unit.
Hence the new normalized vector $[(r_i)_0]^{-1}r_i$ is integral.
This reasoning permits a common component of $R$ and $D$.

Evaluate $\sigma$ on this integral log jet and transport the line back by the level-zero projective transformation, an isomorphism over the truncated base.
In an integral frame the coefficient of $Y^\alpha$ is the value of
\[
                    u^{c(\alpha)}v^{w(\alpha)}D_\alpha\sigma
\]
at the initial jet, by \eqref{eq:scaled}.
To test all polynomial coefficients simultaneously at a prime divisor with local ring $A_0$ and uniformizer $\pi$, take $A=A_0[y]_{(\pi)}$ and the tautological log variables $y$ in the adapted chart.
The valuation of a polynomial in $y$ is the minimum valuation of its coefficients.
This proves the required coefficient bounds there.
The energy is still at most $t$ on the \'etale chart, since Witt addition preserves the energy bound and base and line transport involve only level zero.
By local freeness of $\JJ_t$ and normality, regularity after the stated twist at every divisor gives the global extension.

\subsection{Displacing only the positive slots}

Now take $A$ to be the local ring of a prime divisor and let $r,\delta$ be the orders of $u,v$.
Start with any integral log jet at its base, for example the zero positive slots in an adapted chart.
Represent its projection by homogeneous Witt coordinates $(b_0,\ldots,b_n)$ with some $b_i$ a unit.
Let $w=(b_0)_0$, nonzero in $L$, and set $a_i=(b_i)_0/w$ for $i>0$.
Prescribe instead the projective Witt coordinates
\[
       \bigl([w],\ [w](a_1,\xi_{1,1},\ldots,\xi_{m,1}),\ldots,
                       [w](a_n,\xi_{1,n},\ldots,\xi_{m,n})\bigr)
\]
in independent positive slots $\xi$.
Their zero slots are unchanged and the positive slots for $i>0$ are $w^{p^j}\xi_{j,i}$.
Thus the representative is integral over $A[\xi]$ even when $w$ has positive valuation.
The same coordinate as before is a unit.
In its chart the target displacement is integral and in $I_1$.
Over $L[\xi]$ the affine projected slots are precisely the prescribed indeterminates.

Evaluate the formal inverse through slot $j\ge1$.
A degree-$\nu$ term has numerator in $I_\nu$ and vanishes if $\nu>j$.
For $\nu\le j$, \eqref{eq:clear} on this truncation clears its denominator with the power
\[
                  (2\nu-1)+(j-\nu)\le 2j-1
\]
of $[u]$.
Thus $[u]^{2j-1}$ makes the whole displaced coordinate integral through slot $j$, including the original value.
The ordinary source slot $j$ consequently has coefficient poles of order at most $(2j-1)p^j r$.
Dividing a boundary slot by the $p^j$-th power of its unchanged base costs at most $p^j\delta$ more.
The total per slot factor is at most
\[
                     ((2j-1)r+\delta)p^j\le 2(r+\delta)jp^j .
\]
All base coefficients in the adapted frame stayed integral.
Pairing the negative twist with $x_0^\lambda$ introduces no poles.
Summing over the factors of each monomial of energy at most $t$ proves the bound $2t(r+\delta)$ for every coefficient in $\xi$.
This completes the proof of \Cref{lem:poles}.

\section{Presenting the components of a family}\label{app:operations}

We describe the implementation of \Cref{lem:split,lem:double} using \Cref{lem:finite}. The input consists of equations over the fields of \Cref{sec:finite}. The extra care here concerns reduced geometric components of fibers that may themselves be nonreduced.

\paragraph{Field extensions and elimination.}
For factorization over a finite separable extension, start with a square-free monic polynomial. Translate its variable by an integer multiple of a primitive element until the norm is square-free. Distinct conjugates of the primitive element give disjoint translated root sets outside finitely many translates. Factor the norm over the rational function field as in \Cref{sec:finite} and take greatest common divisors over the extension. An automorphism carrying one root of the chosen copy to another fixes the primitive element, so each orbit over the smaller field meets the chosen copy in one orbit over the extension. Repeated factors can be handled by square-free decomposition. We use the Gr\"obner basis operations of~\cite{CLO} and the constructible elimination in \Cref{lem:finite}.

\paragraph{Geometric components by certificates.}
Over an algebraic closure enumerate irreducible affine hypersurfaces and rational maps from them into the given affine space, including constant maps from a point. Test absolute irreducibility of a polynomial by comparing coefficients in candidate factorizations of smaller positive degrees. Require denominators to be nonzero in the function field. Compute the prime ideal of the closure of each image by elimination. Every integral affine variety occurs, since its function field is a finite separable extension of a purely transcendental field and hence has an irreducible hypersurface model. The original coordinates are rational functions on that model.

Search finite lists for equality of the union with the required support, testing both inclusions by constructible elimination. Remove redundant members by inclusion. Existence of the irreducible decomposition guarantees termination. Take projective closures of affine components in projective charts and remove duplicates and inclusions again. Intersecting the prime ideals gives radical equations. To descend an invariant output, take a finite normal extension containing the coefficients. In a fixed monomial order the unique reduced Gr\"obner basis of its invariant ideal is fixed by the Galois group. This gives equations over the original field. Decomposition over the original field itself can use unions of Galois orbits.

\paragraph{Spreading the presentations.}
Run this procedure over an algebraic closure of the function field of an integral base. All the coefficients belong to one finite extension. After localizing the affine base, a monic minimal polynomial for a primitive element gives an integral finite free cover. Invert the discriminant and shrink the base to its smooth locus. The cover is then smooth. Absolute irreducibility of a presenting hypersurface and nonvanishing of denominators survive on a computable open by the coefficient tests above. For each elimination keep the leading coefficients, the two-way expressions of generators and the reductions of the finitely many basis pairs. After inverting their denominators and necessary leading coefficients, the specialized basis is still a Gr\"obner basis with the same leading monomials. This also applies to defining projective closures by elimination using a free scaling variable for the affine cone. Thus the component equations on the open define geometrically integral fibers as schemes. On the affine charts use monic leading terms and the same basis reductions over the localized base ring. The standard monomials give a free module basis, proving flatness. Test equality of their union with the original support by projecting failures of the two inclusions. Remove the closures of those images. Each closure misses the generic point by constructibility. Images of discarded closed sets on the finite cover can be removed on the original base.

\paragraph{Smooth models and maps.}
Find a projective resolution by enumerating smooth projective integral subvarieties of a product with the target, together with the projection and an inverse on dense opens. Such data exist by resolution and the graph construction. Test smoothness by the Jacobian criterion in the known dimension. Test nonempty opens, inverse maps and regular formulas by polynomial identities after localization. For reduced sources equalities of morphisms to separated targets may be tested on geometric points. For identities of schemes use ideal membership. Spread the projective source by the preceding paragraph and keep the open isomorphisms by removing the images of the failed tests. Delete the closures of the images of points where the fiber Jacobian test fails. A flat finitely presented morphism with smooth geometric fibers is smooth~\cite[Tag \stacks{01V9}]{Stacks}. Dimension bounds in families follow from leading monomials on a generic open and recursion on the complement. The genus of a smooth integral projective curve is one minus the constant term of its Hilbert polynomial. We thus obtain all the data of \Cref{lem:split} except for the separate general-type test.

\paragraph{Constructing the cover.}
For the compactifications use projective closure and the preceding resolution search. To implement \Cref{lem:double}, take $L$ to be the hyperplane class and search among homogeneous forms of degree $2l$ on the base embedding. Their restrictions constitute a base-point-free system to which the proof applies. The cover is given on trivializing charts by adjoining a square root with the line bundle transition maps. Homogenize the quadratic equation in the projective bundle of the trivial line plus the twisting line. The equation misses the infinity section. Embed the bundle into a product by twisting its defining sum of line bundles until generated by the given monomials and using the resulting quotient presentation, dualizing for the lines convention. Segre embeddings finish the construction. Each candidate in \Cref{prop:uniform} therefore has finite projective equations.

Every open used above is given by explicit localization or by deleting a computed closed subset. Parameters outside it require a new call on the original input over the smaller base. No step needs to recognize stabilization of an enumeration of exceptional subvarieties.

\Needspace{12\baselineskip}
\section*{Earlier versions and use of AI}
\phantomsection\addcontentsline{toc}{section}{Earlier versions and use of AI}
\markboth{Earlier versions and use of AI}{}
Two preprints by the authors appeared on December 20, 2026.
\href{https://github.com/yyxxddjj/math-preprints/tree/47ad3e540ad3e718ad2cb822ead8cb3c793a7c6e/2026-12-geometric-lang-locus}{\emph{Computing the Geometric Lang Exceptional Locus}}
contains the pair algorithm. Its first two theorems, first corollary and equations \eqref{eq:union}--\eqref{eq:curve} retain their numbering here.
Theorems 1.1--1.3 and Corollary 1.4 of
\href{https://github.com/yyxxddjj/math-preprints/tree/65cb1fb7065e31d42424159d6ceb849772bb2e26/2026-12-relative-lang-locus}{\emph{Relative Lang Exceptional Loci and Hyperbolicity of Projective Surfaces}}
appear here as Theorems~\ref{thm:closed}--\ref{thm:surf} and Corollary~\ref{cor:surfaces}. The connection between the arguments is given in \Cref{sec:effective}.

AI systems including OpenAI Codex assisted extensively with proof development, reference checks, drafting and revision.
Separate AI readers reviewed the earlier manuscripts. Codex assisted with the combined version and its internal checks. These checks do not constitute human peer review or formal verification. We use the external results in the versions cited below.

\clearpage
\markboth{References}{}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{refs}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{{Ope}26b}

\bibitem[ADT20]{ADT}
Kenneth Ascher, Kristin DeVleming, and Amos Turchet.
\newblock Hyperbolicity and uniformity of varieties of log general type, 2020.
\newblock \href{https://arxiv.org/abs/1807.05946v5}{arXiv:1807.05946v5}.

\bibitem[AV96]{AV}
Dan Abramovich and Jos{\'e}~Felipe Voloch.
\newblock \href{https://nyjm.albany.edu/j/1996/Abramovich-Voloch.pdf}{{Lang}'s
  conjectures, fibered powers, and uniformity}.
\newblock {\em New York Journal of Mathematics}, 2:20--34, 1996.

\bibitem[BDPP04]{BDPP}
S{\'e}bastien Boucksom, Jean-Pierre Demailly, Mihai P{\u a}un, and Thomas
  Peternell.
\newblock The pseudo-effective cone of a compact {K{\"a}hler} manifold and
  varieties of negative {Kodaira} dimension, 2004.
\newblock \href{https://arxiv.org/abs/math/0405285v1}{arXiv:math/0405285v1}.

\bibitem[BGA22]{BGA}
Alessandra Bertapelle and Cristian~D. Gonz{\'a}lez-Avil{\'e}s.
\newblock The {Greenberg} functor revisited, 2022.
\newblock \href{https://arxiv.org/abs/1311.0051v6}{arXiv:1311.0051v6}.

\bibitem[BM95]{BM}
Edward Bierstone and Pierre~D. Milman.
\newblock Canonical desingularization in characteristic zero by blowing up the
  maximum strata of a local invariant, 1995.
\newblock
  \href{https://arxiv.org/abs/alg-geom/9508005v2}{arXiv:alg-geom/9508005v2}.

\bibitem[Bor15]{Bor}
James Borger.
\newblock The basic geometry of {Witt} vectors, {II}: Spaces, 2015.
\newblock \href{https://arxiv.org/abs/1006.0092v2}{arXiv:1006.0092v2}.

\bibitem[BP26]{BP}
Francesco Bastianelli and Gianluca Pacienza.
\newblock Subvarieties of complete intersections of large degree, 2026.
\newblock \arxiv{2602.13083v1}.

\bibitem[Cad26]{Cad}
Beno{\^\i}t Cadorel.
\newblock Generalized algebraic {Morse} inequalities and {Hasse}--{Schmidt} jet
  differentials, 2026.
\newblock \href{https://arxiv.org/abs/2604.19207v1}{arXiv:2604.19207v1}.

\bibitem[CDL24]{CDL}
Fran{\c c}ois Cossec, Igor Dolgachev, and Christian Liedtke.
\newblock {Enriques} surfaces {I}, 2024.
\newblock
  \href{https://sites.lsa.umich.edu/idolga/wp-content/uploads/sites/1334/2024/08/EnriquesOne.pdf}{Authors'
  text}, 19 April.

\bibitem[CGL22]{CGL}
Xi~Chen, Frank Gounelas, and Christian Liedtke.
\newblock Curves on {K3} surfaces.
\newblock {\em Duke Mathematical Journal}, 171(16):3283--3362, 2022.
\newblock Numbering as in \arxiv{1907.01207v4}.

\bibitem[CGL26]{CGLe}
Xi~Chen, Frank Gounelas, and Christian Liedtke.
\newblock Erratum to \emph{Curves on {K3} surfaces}, 2026.
\newblock
  \href{https://drive.google.com/file/d/1wXkcZCEUCH1pOuE_mStz3MnJVNQMGQt6/view}{Authors'
  note}, 7 July.

\bibitem[Che01]{Chen}
Xi~Chen.
\newblock On algebraic hyperbolicity of log surfaces, 2001.
\newblock \href{https://arxiv.org/abs/math/0103084v2}{arXiv:math/0103084v2}.

\bibitem[CHLX26]{CHLX}
Tao Cui, Lei Hou, Jianjun Liu, and Song-Yan Xie.
\newblock A symmetry method for key vanishing lemmas and the 2-jet
  {Riemann--Roch} thresholds, 2026.
\newblock \arxiv{2606.19155v3}.

\bibitem[CLO15]{CLO}
David~A. Cox, John Little, and Donal O'Shea.
\newblock {\em Ideals, Varieties, and Algorithms}.
\newblock Springer, fourth edition, 2015.
\newblock
  \href{https://link.springer.com/book/10.1007/978-3-319-16721-3}{Publisher's
  edition}.

\bibitem[CP15]{CPbig}
Fr{\'e}d{\'e}ric Campana and Mihai P{\u a}un.
\newblock \href{https://www.numdam.org/item/10.5802/aif.2945.pdf}{Orbifold
  generic semi-positivity: an application to families of canonically polarized
  manifolds}.
\newblock {\em Annales de l'Institut Fourier}, 65(2):835--861, 2015.

\bibitem[CP17]{CPquot}
Fr{\'e}d{\'e}ric Campana and Mihai P{\u a}un.
\newblock Foliations with positive slopes and birational stability of orbifold
  cotangent bundles, 2017.
\newblock \href{https://arxiv.org/abs/1508.02456v4}{arXiv:1508.02456v4}.

\bibitem[CR18]{CR}
Izzet Coskun and Eric Riedl.
\newblock Algebraic hyperbolicity of the very general quintic surface in
  {$\mathbb P^3$}, 2018.
\newblock \arxiv{1804.04107v1}.

\bibitem[Dem10]{Dem}
Jean-Pierre Demailly.
\newblock Holomorphic {Morse} inequalities and the {Green}--{Griffiths}--{Lang}
  conjecture, 2010.
\newblock \href{https://arxiv.org/abs/1011.3636v2}{arXiv:1011.3636v2}.

\bibitem[DL00]{DL}
Gerd-Eberhard Dethloff and Steven Shin-Yi Lu.
\newblock Logarithmic jet bundles and applications, 2000.
\newblock \href{https://arxiv.org/abs/math/0001093v1}{arXiv:math/0001093v1}.

\bibitem[Duv]{Duval}
Julien Duval.
\newblock Around {Brody} lemma.
\newblock
  \href{https://www-fourier.univ-grenoble-alpes.fr/~demailly/source_files/hypbook/Duval/brody.pdf}{Lecture
  notes}, \S1.

\bibitem[EFS01]{EFS}
David Eisenbud, Gunnar Fl{\o}ystad, and Frank-Olaf Schreyer.
\newblock Sheaf cohomology and free resolutions over exterior algebras, 2001.
\newblock \href{https://arxiv.org/abs/math/0104203v2}{arXiv:math/0104203v2}.

\bibitem[EHV92]{EHV}
David Eisenbud, Craig Huneke, and Wolmer Vasconcelos.
\newblock \href{https://eisenbud.github.io/papers/pdfs/1992-001.pdf}{Direct
  methods for primary decomposition}.
\newblock {\em Inventiones Mathematicae}, 110:207--235, 1992.

\bibitem[ELM{\etalchar{+}}05]{ELMNP}
Lawrence Ein, Robert Lazarsfeld, Mircea Musta{\c t}{\u a}, Michael Nakamaye,
  and Mihnea Popa.
\newblock
  \href{https://intlpress.com/site/pub/files/_fulltext/journals/pamq/2005/0001/0002/PAMQ-2005-0001-0002-a008.pdf}{Asymptotic
  invariants of line bundles}.
\newblock {\em Pure and Applied Mathematics Quarterly}, 1(2):379--403, 2005.

\bibitem[GH85]{GH}
Phillip Griffiths and Joe Harris.
\newblock On the {Noether--Lefschetz} theorem and some remarks on
  codimension-two cycles.
\newblock {\em Mathematische Annalen}, 271:31--51, 1985.
\newblock
  \href{https://publications.ias.edu/sites/default/files/noether.pdf}{Article
  PDF}.

\bibitem[GHX26]{GHX}
Bin Guo, Lei Hou, and Song-Yan Xie.
\newblock Entire curves on surfaces of log general type, 2026.
\newblock 21 December, \arxiv{2612.24584v3}. First version, \emph{Entire curves
  on surfaces of general type}, 15 December, \arxiv{2612.24584v1}.

\bibitem[GKP15]{GKP}
Daniel Greb, Stefan Kebekus, and Thomas Peternell.
\newblock Movable curves and semistable sheaves, 2015.
\newblock \href{https://arxiv.org/abs/1408.4308v2}{arXiv:1408.4308v2}.

\bibitem[HMX14]{HMX}
Christopher~D. Hacon, James McKernan, and Chenyang Xu.
\newblock \href{https://doi.org/10.4007/annals.2014.180.2.3}{{ACC} for log
  canonical thresholds}.
\newblock {\em Annals of Mathematics}, 180:523--571, 2014.

\bibitem[Jav20]{Jav}
Ariyan Javanpeykar.
\newblock The {Lang}--{Vojta} conjectures on projective pseudo-hyperbolic
  varieties, 2020.
\newblock \href{https://arxiv.org/abs/2002.11981v1}{arXiv:2002.11981v1}.

\bibitem[JK20]{JK}
Ariyan Javanpeykar and Ljudmila Kamenova.
\newblock Demailly's notion of algebraic hyperbolicity: geometricity,
  boundedness, moduli of maps, 2020.
\newblock \href{https://arxiv.org/abs/1807.03665v3}{arXiv:1807.03665v3}.

\bibitem[{Ope}26a]{ABC}
{OpenAI}.
\newblock The {abc} conjecture, 2026.
\newblock December 11.
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-abc-conjecture-December-11-2026/paper.pdf}{Preprint
  at revision \texttt{25d68c07}}.

\bibitem[{Ope}26b]{G}
{OpenAI}.
\newblock Log abundance in characteristic zero, 2026.
\newblock September 24.
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Log-abundance-in-characteristic-zero-September-24-2026/paper.pdf}{Preprint
  at revision \texttt{25d68c07}}.

\bibitem[{Ope}26c]{V}
{OpenAI}.
\newblock Vojta's conjecture and strong {Bombieri}--{Lang}, 2026.
\newblock December 11.
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{Preprint
  at revision \texttt{25d68c07}}.

\bibitem[PTvL14]{PTvL}
Bjorn Poonen, Damiano Testa, and Ronald van Luijk.
\newblock Computing {N{\'e}ron}--{Severi} groups and cycle class groups, 2014.
\newblock \href{https://arxiv.org/abs/1210.3720v4}{arXiv:1210.3720v4}.

\bibitem[Rab14]{Rab}
Joseph Rabinoff.
\newblock The theory of {Witt} vectors, 2014.
\newblock \href{https://arxiv.org/abs/1409.7445v1}{arXiv:1409.7445v1}.

\bibitem[Ser26]{Lean}
Luke Sernau.
\newblock {abc}, {Riemann}, {Vojta} and related theorems, in {Lean} 4, 2026.
\newblock
  \href{https://github.com/lsernau/abc-lean/tree/6b1a33c1a32933e35fb9584b09ac00f74f4eea16}{Research
  artifact, revision \texttt{6b1a33c1}}. See
  \href{https://github.com/lsernau/abc-lean/blob/6b1a33c1a32933e35fb9584b09ac00f74f4eea16/src/Theorems/LangVojta.lean#L98-L125}{\texttt{LangVojta.lean}}
  and
  \href{https://github.com/lsernau/abc-lean/blob/6b1a33c1a32933e35fb9584b09ac00f74f4eea16/src/Theorems/UniformBombieriLang.lean#L63-L78}{\texttt{UniformBombieriLang.lean}}.

\bibitem[Tak08]{Tak}
Shigeharu Takayama.
\newblock Taj{\=u} hy{\=o}jun keishiki no kakuch{\=o} to sono {\=o}y{\=o}
  [{E}xtension of pluricanonical forms and its applications], 2008.
\newblock Algebra Symposium, Morioka.
  \href{https://www.mathsoc.jp/section/algebra/algsymp_past/algsymp08_files/takayama.pdf}{Author's
  survey}, Theorem~1.5(2).

\bibitem[Tem17]{Tem}
Michael Temkin.
\newblock Functorial desingularization over {$\mathbf{Q}$}: boundaries and the
  embedded case, 2017.
\newblock \href{https://arxiv.org/abs/0912.2570v3}{arXiv:0912.2570v3}.

\bibitem[{The}26]{Stacks}
{The Stacks Project Authors}.
\newblock The {Stacks} project, 2026.
\newblock \href{https://stacks.math.columbia.edu}{Online reference}. Individual
  tags are linked in the text.

\bibitem[vBJK23]{BJK}
Raymond van Bommel, Ariyan Javanpeykar, and Ljudmila Kamenova.
\newblock Boundedness in families with applications to arithmetic
  hyperbolicity, 2023.
\newblock \href{https://arxiv.org/abs/1907.11225v3}{arXiv:1907.11225v3}.

\bibitem[Wib06]{Wib}
Michael Wibmer.
\newblock Gr{\"o}bner bases for families of affine or projective schemes, 2006.
\newblock \href{https://arxiv.org/abs/math/0608019v1}{arXiv:math/0608019v1}.

\bibitem[XZ26]{XZ}
Song-Yan Xie and Shengyuan Zhao.
\newblock {Kobayashi} hyperbolicity of general surfaces via the {Poincar\'e}
  problem, 2026.
\newblock \arxiv{2609.06644v1}.

\bibitem[Yas21]{Yas}
Takehiko Yasuda.
\newblock The isomorphism problem of projective schemes and related algorithmic
  problems, 2021.
\newblock \href{https://arxiv.org/abs/2107.09277v2}{arXiv:2107.09277v2}.

\end{thebibliography}
\end{document}